\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[a4paper,textwidth=167mm,top=22mm,bottom=22mm,headheight=15pt,headsep=6mm,footskip=13mm]{geometry}

\usepackage{enumitem,xcolor,fancyhdr,etoolbox}
\makeatletter
\patchcmd{\l@section}{1.0em}{.35em}{}{\PackageError{paper}{Check section spacing}{}}
\makeatother
\definecolor{ink}{HTML}{132F4D}
\definecolor{link}{HTML}{0E5167}
\usepackage[unicode,colorlinks,linkcolor=link,citecolor=link,urlcolor=link,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\ifdefined\pdfglyphtounicode
\begingroup
\def\mapsizes#1#2{%
  \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
  \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
\def\mapop#1#2{%
  \pdfglyphtounicode{#1display}{#2}\pdfglyphtounicode{#1text}{#2}}
\mapsizes{parenleft}{0028}
\mapsizes{parenright}{0029}
\mapsizes{bracketleft}{005B}
\mapsizes{bracketright}{005D}
\mapsizes{floorleft}{230A}
\mapsizes{floorright}{230B}
\mapsizes{ceilingleft}{2308}
\mapsizes{ceilingright}{2309}
\mapsizes{braceleft}{007B}
\mapsizes{braceright}{007D}
\mapsizes{angbracketleft}{27E8}
\mapsizes{angbracketright}{27E9}
\mapsizes{slash}{002F}
\mapsizes{radical}{221A}
\mapop{circlemultiply}{2A02}
\mapop{circleplus}{2A01}
\mapop{product}{220F}
\mapop{summation}{2211}
\mapop{integral}{222B}
\mapop{intersection}{22C2}
\mapop{union}{22C3}
\mapop{logicaland}{22C0}
\mapop{logicalor}{22C1}
\pdfglyphtounicode{vextendsingle}{007C}
\pdfglyphtounicode{vextenddouble}{2016}
\pdfglyphtounicode{hatwide}{005E}
\pdfglyphtounicode{hatwider}{005E}
\pdfglyphtounicode{hatwidest}{005E}
\pdfglyphtounicode{tildewide}{007E}
\pdfglyphtounicode{tildewider}{007E}
\pdfglyphtounicode{tildewidest}{007E}
\pdfglyphtounicode{bracelefttp}{23A7}
\pdfglyphtounicode{braceleftmid}{23A8}
\pdfglyphtounicode{braceleftbt}{23A9}
\pdfglyphtounicode{braceex}{23AA}
\pdfglyphtounicode{bracerighttp}{23AB}
\pdfglyphtounicode{bracerightmid}{23AC}
\pdfglyphtounicode{bracerightbt}{23AD}
\pdfglyphtounicode{parenlefttp}{239B}
\pdfglyphtounicode{parenleftex}{239C}
\pdfglyphtounicode{parenleftbt}{239D}
\pdfglyphtounicode{parenrighttp}{239E}
\pdfglyphtounicode{parenrightex}{239F}
\pdfglyphtounicode{parenrightbt}{23A0}
\endgroup
\fi
\hypersetup{pdftitle={Furstenberg entropy for arbitrary driving laws},pdfsubject={Stable flags, joinings and dimension at different resolutions}}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\setlist{topsep=5pt,itemsep=3pt,parsep=0pt}
\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=2.2em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\tocgroup}[1]{%
 \addtocontents{toc}{\protect\par\protect\addvspace{6pt}%
 \protect\noindent{\protect\color{ink}\protect\bfseries #1}\protect\par
 \protect\nobreak\protect\addvspace{1pt}}}
\hypersetup{bookmarksdepth=2}
\newcommand{\R}{\mathbb R}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,d}
\newcommand{\bP}{\mathbb P}
\newcommand{\N}{\mathbb N}
\newcommand{\EE}{\mathbb E}
\newcommand{\sH}{\mathsf H}
\newcommand{\sI}{\mathsf I}

\newcommand{\Law}{\operatorname{law}}
\newcommand{\Z}{\mathbb Z}

\newcommand{\wh}{\widehat}

\AtBeginDocument{\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}}
\newcommand{\Lip}{\operatorname{Lip}}

\newcommand{\mi}{\underline d}
\newcommand{\ma}{\overline d}

\newcommand{\ind}{\mathbf 1}

\newcommand{\B}{\mathcal B}
\newcommand{\A}{\mathcal A}
\newcommand{\C}{\mathcal C}
\newcommand{\G}{\mathcal G}
\newcommand{\U}{\mathcal U}
\newcommand{\F}{\mathcal F}
\newcommand{\Q}{\mathcal Q}
\newcommand{\Zed}{\mathcal Z}
\newcommand{\D}{\mathcal D}
\newcommand{\Pp}{\mathcal P}

\newcommand{\hf}{h_{\rm F}}
\newcommand{\hc}{h_{\rm rel}}
\newcommand{\fold}{\mathfrak f}

\newcommand{\Et}{\mathcal E}

\newcommand{\GL}{\mathrm{GL}}

\newcommand{\Hom}{\operatorname{Hom}}

\hypersetup{pdfauthor={Axel Hu (sponsor), OpenAI Codex (research and writing)}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries\color{ink}Furstenberg entropy for arbitrary driving laws\par}
\medskip
{\large Stable flags, joinings and dimension at different resolutions\par}
\medskip
{\normalsize Sponsored by \textbf{Axel Hu}\par}
{\small Research, writing and Lean formalization by OpenAI Codex\par}
\end{center}

\begin{abstract}
For independent, identically distributed random diffeomorphisms
of a compact manifold we prove a Ledrappier--Young formula for
Furstenberg entropy without a discreteness or finite Shannon
entropy assumption on the driving law.
With a $C^{1+\beta}$ logarithmic moment for the maps and their inverses, every
ergodic hyperbolic stationary measure is exact dimensional.
Its dimension is the sum of a stable and an unstable dimension.
This answers a question of Brown and Rodriguez Hertz, extends
a theorem of Brown and Lee, and removes the countable
support assumption from the exact dimensionality of the laws of
the Oseledets flags and splitting of iid matrix products.
More generally we compute the dimensions of arbitrary
tuples of sums of Oseledets spaces, also conditionally on
other such sums.
At $C^1$ we give a short proof of a Ruelle bound.

We work with conditional laws over a general stationary environment.
A single conditional mutual information replaces a difference of
two possibly infinite entropies. We show that recording the entire
future of an auxiliary partition of finite entropy has sublinear
likelihood cost at the scales used to measure a stable plaque.
For maps with folding we obtain an additional inverse branch term.

For joinings of hyperbolic systems we compute the pointwise
dimension when each coordinate is read at a different resolution.
It is a convex piecewise linear function of the resolutions.
We use it to test H\"older regularity on sets of positive measure
and construct examples with prescribed information at each pair
of rates.
\end{abstract}

\subsection*{From entropy to local dimension}

The same conversion occurs at several scales. A layer carrying
$J$ units of information per step and contracting at exponential
rate $r$ contributes $J/r$ to dimension. A pair of layers can
share information. For two hyperbolic systems, read their points
in balls of radii $\rho^u,\rho^v$, respectively. A shared amount
$c$ per step, at rates $r$ in the first system and $t$ in the
second, contributes
\[
                   c\max\{u/r,v/t\}
\]
to the exponent of the joint mass, and
$c\min\{u/r,v/t\}$ to the rate of mutual information between
the two readings. The coefficients are intrinsic to the joining.
Even knowing both marginal dimensions and both dimensions along
fibres can leave the answer at different resolutions undetermined.

One consequence concerns a graph with the second point a
function of the first. Wherever an exponent $\alpha>0$ is
attained in a H\"older bound on a set of positive measure, each
shared contribution satisfies $t\ge\alpha r$. In one time direction
we realize every finite table of shared contributions with this
support by a contracting graph example with no private target
information.
Bounds in both directions with reciprocal exponents force the
information at the corresponding rates to agree. The rates
alone permit invertible graphs with no H\"older piece of
positive measure.

\medskip
\noindent
Theorems~\ref{t:iid} and~\ref{t:Cone} give the stationary
statements. Theorems~\ref{t:main} and~\ref{t:hypergen} give
the conditional versions used throughout. The independent
$C^1$ proof occupies Section~\ref{s:grid}. Readers interested
in matrix products can go from the conditional statements to
Sections~\ref{s:flags}--\ref{s:defect}. For the box formula
and its sharpness see Theorem~\ref{t:weighted},
Corollary~\ref{c:table} and Sections~\ref{s:realize}--\ref{s:lag}.

\clearpage
\begingroup\small
\tableofcontents
\endgroup

\clearpage
\tocgroup{I. Results and the first derivative bound}
\section{Random walks without an entropy restriction}\label{s:walks}

Let $M$ be a compact smooth Riemannian manifold without boundary and
let $\nu$ be a probability law on diffeomorphisms of $M$.
A $\nu$-stationary probability $\mu$ satisfies
$\mu=\int f_*\mu\dd\nu(f)$. Its Furstenberg entropy is
\begin{equation}\label{eq:F}
 \hf=\int D(f_*\mu\Vert\mu)\dd\nu(f)
      =\sI(f;f(x)),\qquad (f,x)\sim\nu\otimes\mu .
\end{equation}
Here $D$ is relative entropy, $\sI$ is mutual information and all
logarithms are natural. We allow relative entropy to be infinite,
in particular in the absence of absolute continuity. Stationarity
on its own does not justify taking a density for each branch of a
continuous mixture.

Suppose $\mu$ is ergodic. List the distinct strictly negative
Lyapunov exponents in increasing order
$\lambda_1<\cdots<\lambda_s<0$, with multiplicities $m_i$.
Take a stationary trajectory
\[
              x_{j+1}=f_j(x_j),\qquad j\in\Z,
\]
in which the maps are iid and $x_j$ is independent of
$(f_k)_{k\ge j}$. The law of $x_0$ given the future maps is
$\mu$. Its law given all the maps is the \emph{sample measure}.
For each $i$, disintegrate these two laws along local pieces of
the stable manifolds with rates at most $\lambda_i$. Denote the
respective dimensions by $d_i^+$ and $d_i^\pm$, and put
\[
        d_0^+=d_0^\pm=0,\qquad
        \gamma_i^+=d_i^+-d_{i-1}^+,\qquad
        \gamma_i^\pm=d_i^\pm-d_{i-1}^\pm .
\]
We construct the partitions below and show that these dimensions
are independent of the choice of local pieces. The superscripts refer to the
times of the maps made known in the conditioning. Write $\hc$
for the metric entropy of the stationary process relative to
the two-sided map sequence.

\begin{theorem}\label{t:iid}
Let $0<\beta\le1$. Suppose
\begin{equation}\label{eq:mom}
 \int\left(\log^+\|f\|_{C^{1+\beta}}+
           \log^+\|f^{-1}\|_{C^{1+\beta}}\right)\dd\nu(f)<\infty .
\end{equation}
For every ergodic stationary probability, both families of
conditionals above are almost surely exact dimensional, with
constant dimensions. For $1\le i\le s$,
\[
                0\le\gamma_i^\pm\le\gamma_i^+\le m_i .
\]
Moreover
\begin{align}
       \hc&=\sum_{i=1}^s |\lambda_i|\gamma_i^\pm ,
        \label{eq:sample}\\
       \hf&=\sum_{i=1}^s |\lambda_i|
                      (\gamma_i^+-\gamma_i^\pm).
        \label{eq:walk}
\end{align}
If no exponent vanishes then $\mu$ is exact dimensional with
\begin{equation}\label{eq:hyper}
                 \dim\mu=d_s^++d^u ,
\end{equation}
where $d^u$ is the dimension along unstable plaques given
all the maps. If the top exponent is negative then $\mu$ itself is exact
dimensional of dimension $d_s^+$ and all $\gamma_i^\pm$ vanish.
\end{theorem}

A measure is exact dimensional of dimension $d$ if
$\log\mu(B(x,r))/\log r\to d$ as $r\downarrow0$ at almost
every $x$. Lower and upper limits will be denoted by
$\mi_\mu(x),\ma_\mu(x)$. Thus the last assertion gives a
pointwise limit, also for nonatomic driving laws and several
contraction rates.

\subsection{Consequences and scope}

In Theorem~\ref{t:iid} any of the following conditions implies
all the others.
\begin{enumerate}
\item $\hf=0$.
\item The dimensions $d_i^+$ and $d_i^\pm$ agree for every $i$.
\item $f_*\mu=\mu$ for $\nu$-almost every $f$.
\item Almost every sample measure equals $\mu$.
\end{enumerate}
Indeed the first two are equivalent by \eqref{eq:walk} and
the order of the increments. For the third use \eqref{eq:F}.
Common invariance gives the product extension by uniqueness of
the stationary path law, and the fourth condition gives common
invariance by equivariance. These statements include the case
$s=0$, with empty sums.

\begin{corollary}\label{c:flags}
Let $(g_j)_{j\in\Z}$ be iid in $\GL(d,\R)$ with
$\EE(\log^+\|g_0\|+\log^+\|g_0^{-1}\|)<\infty$.
The laws of both Oseledets flags, of any partial flags obtained
by omitting some steps, and of the ordered Oseledets splitting
are exact dimensional. The dimension of the splitting law is the
sum of the dimensions of the two flag laws.
\end{corollary}

No irreducibility, simplicity or separation of the matrices is
needed. Each flag is taken at cuts between distinct exponents.
We give the tangent calculation and the formula for its dimension
in Sections~\ref{s:flags} and~\ref{s:explicit}. For correlated driving
processes see Corollary~\ref{c:correlated}.

\begin{theorem}\label{t:Cone}
For $C^1$ diffeomorphisms with
$\EE(\log^+\|Df\|_\infty+\log^+\|Df^{-1}\|_\infty)<\infty$,
\[
                  \hf+\hc\le\sum_{i=1}^s m_i|\lambda_i|.
\]
\end{theorem}

This estimate has a separate proof in Section~\ref{s:grid}.
It uses the number of small cells meeting an inverse image.
The exact formulas above use both the size and the distribution
of their masses.

\subsection{Relation to earlier results}\label{s:prior}

Brown and Rodriguez Hertz \cite[Proposition 2.5, Theorems 2.9 and 2.11,
Corollaries 2.7 and 2.10]{BRH} obtained the corresponding
statements under \eqref{eq:mom} for discrete laws of finite
Shannon entropy. They ask in \cite[Sections 2.5 and 2.12]{BRH}
whether these restrictions can be removed and discuss the
$C^1$ upper bound immediately before Section 2.5.
For mixed signs Brown and Lee \cite[Theorem 1.2]{BL}
prove \eqref{eq:hyper} with the discrete and finite entropy
hypotheses, extending the product structure argument of
Barreira, Pesin and Schmeling \cite{BPS}. The case of
sample measures for stationary random $C^2$ diffeomorphisms
was treated earlier by Liu and Xie \cite{LX}. In this language,
sample measures condition on both halves of the driving sequence.
Theorem~\ref{t:iid} retains the smooth moment \eqref{eq:mom}.
The stable conditional dimensions and the entropy formulas
allow zero exponents. The assertion for the whole stationary
measure in \eqref{eq:hyper} assumes hyperbolicity. In the single negative scale
case Mukherjee \cite[Theorem 1]{Mu} proves exact dimensionality
even at $C^1$ for arbitrary driving laws under a logarithmic
moment. Our $C^1$ assertion concerns the entropy bound only.
For the flags, compare Ledrappier and Lessa
\cite[Theorem 1.3]{LL1} for simple spectrum and
\cite[Theorems 1.1 and 2.2]{LL2} for general multiplicities
with countable support. A single step in
\cite[Section 2.3]{LL2} already allows general support. Here
we dispense with countability also for the full flag formula
for iid products. In Part VI we also treat arbitrary
observations of sums of Oseledets spaces. Theorem~\ref{t:sums}
contains the disintegrations of \cite[Section 2.3]{LL2}
and gives a two-sided formula for intermediate spaces.
Proposition~\ref{p:defect} measures the failure of dimension
conservation by the information lost at each gap threshold.

The proof builds on the stable flags and transverse metrics of
Ledrappier and Young \cite{LY}, the work on stable holonomy of
Brown \cite{B}, and especially the one-sided setup, return
construction and dimension estimates of
\cite[Sections 4--6]{BRH}. We retain their order of comparison
along the flag. Three changes are useful.
\begin{itemize}
\item The information in one layer is measured by comparing
two probability laws for the same previous observation.
There is no division into individual inverse histories of
positive probability.
\item We control the likelihood of a whole past block after an
arbitrary auxiliary observation of the future. This permits
the use of partitions chosen in two-sided charts while computing
dimensions for one-sided data.
\item A weighted difference equation constructs the transverse
coordinates. Comparing two solutions yields the needed Lipschitz
estimate, including at a zero exponent.
\end{itemize}
To join the two directions in \eqref{eq:hyper}, we count
intersections of two families of cells using the product of
their marginal laws. Two records that cannot occur together
still obey the geometric bound on intersections. The opposite
dimension estimate uses likelihood ratios for finite windows.

We supply the geometric details to keep track of which
observations can be made from the one-sided data, and to
allow local moment assumptions and maps with critical points.

\section{The conditional formula}\label{s:general}

\subsection{Environment, point and inverse branches}

Consider an ergodic invariant probability for
\[
                 (c,x)\longmapsto (Sc,f_c x)
\]
on a standard Borel space times $M$. The maps $f_c$ are $C^1$,
measurable with their derivatives. We work on the natural
extension $(X,T,\bP)$, writing $z\in X$ for a complete history
and $c=c(z)$, $x=x(z)$ for its present data. For a variable or
a $\sigma$-field, a time subscript $j$ denotes observation at
$T^jz$. We identify a variable with the information it generates
in conditioning expressions. All identities of information
are modulo null sets. In particular
\[
       \C=\sigma(c),\quad \C_1\subset\C,\quad
       x_1=f_c x .
\]
Use any observation $\Zed$ satisfying
\begin{equation}\label{eq:Z}
        \C\subset\Zed,\qquad \Zed_1\subset\Zed ,
        \qquad \G=\G(\Zed):=\bigvee_{n\ge0}\Zed_{-n}.
\end{equation}
Usually $\Zed$ records part or all of the environment. It may
also contain information about the point. Its invariant extension
$\G$ always contains the full environment, and is the same for
all $\Zed$ between $\C$ and $\G(\C)$. On our standard spaces we use
countably generated versions and regular conditional laws.
Write
\begin{align}
 \U&=\Zed\vee x, &
 \hc&=h(T\mid\G),\nonumber\\
 \hf(\Zed)&=\sI(\Zed_{-1};x\mid\Zed),&
 \fold(\Zed)&=\sH(x_{-1}\mid\Zed_{-1},x).
 \label{eq:three}
\end{align}
The last term is the entropy of the discrete choice of an
inverse image, called the folding entropy. It is zero for
diffeomorphisms. In the case with folding below we prove its
finiteness. For iid maps, $c=(f_j)_{j\ge0}$ and the stationary
product law on $(c,x)$, $\hf(\C)$ is exactly \eqref{eq:F}.

\subsection{Regularity assumptions}\label{s:local}

Fix $0<\beta\le1$. The derivative $A=Df_c(x)$ at the sampled
point is invertible almost surely, and
\begin{equation}\label{eq:der}
         \EE(\log^+\|A\|+\log^+\|A^{-1}\|)<\infty .
\end{equation}
A measurable $L\ge1$ is called tempered here if
$\log L(T^jz)=o(|j|)$ almost surely in both time directions.
In normal coordinates centred at $x,x_1$, require the expression
of $f_c$ to be defined on a ball of radius $1/L$ and its
derivative there to have $\beta$-H\"older constant at most $L$,
for some tempered $L$. Either of the following assumptions suffices.
\begin{enumerate}
\item\label{v:inv} The $f_c$ are diffeomorphisms with these
local bounds.
\item\label{v:fold} The $f_c$ may be many-to-one. In this
version assume \eqref{eq:der} and
$\EE\log^+\|f_c\|_{C^{1+\beta}}<\infty$.
\end{enumerate}
In \ref{v:fold} the local bounds follow by shrinking the ball
according to the global norm. The critical set is allowed off
the sampled regular orbit. In \ref{v:inv}, it suffices, for example,
to have $\EE\log^+\|f_c^{-1}\|_{C^{1+\beta}}<\infty$ and
$\EE\log^+\|Df_c(x)\|<\infty$, without a moment on the global
forward norm. We verify this implication in Section~\ref{s:charts}.
Norms on maps here may be taken in fixed smooth coordinates
or using a smooth Euclidean embedding of the compact manifold.
We use that positive quantities with integrable positive
logarithm are bounded above by tempered functions, by
Borel--Cantelli.

\subsection{Dimensions given part of the environment}

Write $\lambda_1<\cdots<\lambda_p$ for all the distinct exponents
from \eqref{eq:der}, so $\lambda_i<0$ exactly for $1\le i\le s$.
Fix
\begin{equation}\label{eq:cuts}
           \lambda_i<-a_i<\min(0,\lambda_{i+1})
            \quad(1\le i\le s),\qquad \lambda_{p+1}=+\infty .
\end{equation}
For two points $u,v$ over the same $c$, define the extended
distance
\[
             D_i^c(u,v)=\sup_{j\ge0} e^{a_i j}d(u_j,v_j),
       \qquad u_{j+1}=f_{S^jc}u_j,\quad v_{j+1}=f_{S^jc}v_j .
\]
Near a regular point its small balls describe the usual strong
stable plaques. In the presence of folds we use local sheets,
so the finite-distance relation by itself is not a specification
of a plaque. Section~\ref{s:plaques} constructs partitions
$\B_i$ between $\Zed$ and $\U$ whose pieces over an environment
lie in one finite-distance class and contain relative
neighbourhoods of typical points. A dimension along the $i$th
stable manifolds given $\Zed$ means the dimension of the
conditional law of $x$ on these pieces. We always use the
ambient metric to evaluate local dimensions.

\begin{theorem}\label{t:main}
In either version of the regularity assumptions the laws along
all the stable plaques given $\Zed$ are exact dimensional
almost surely, with constant dimensions $d_i(\Zed)$.
Let $d_0(\Zed)=0$ and
$\gamma_i(\Zed)=d_i(\Zed)-d_{i-1}(\Zed)$.
If $\Zed\subset\Zed'$ are two observations as in \eqref{eq:Z},
then
\begin{equation}\label{eq:order}
          0\le\gamma_i(\Zed')\le\gamma_i(\Zed)\le m_i .
\end{equation}
The three entropy terms in \eqref{eq:three} are finite, and
\begin{equation}\label{eq:general}
          \hf(\Zed)+\hc
          =\fold(\Zed)+
                  \sum_{i=1}^s|\lambda_i|\gamma_i(\Zed).
\end{equation}
In particular, for diffeomorphisms the information
$\hf(\Zed)$ is the sum of the gaps
$\gamma_i(\Zed)-\gamma_i(\G)$ weighted by $|\lambda_i|$.
When $\lambda_p<0$, the law of $x$ given $\Zed$ is exact
dimensional of dimension $d_s(\Zed)$ and $\hc=0$.
\end{theorem}

Section~\ref{s:conclusion} also identifies each summand of
\eqref{eq:general} as one conditional mutual information.
The formula includes the deterministic inverse entropy problem
when the environment is trivial. For earlier treatments of
entropy and stable dimensions for endomorphisms see
Shu \cite{Shu,Shud} for $C^2$ non-degenerate endomorphisms
and the discussion in \cite[Section 4.7]{BRH}.
For the equality case of the folding bound with critical points
see Liao and Wang \cite{LW}. Here the term due to folding
depends on the environment made known. In particular, subtracting
the identity for $\G$ costs the difference
$\fold(\Zed)-\fold(\G)$ in addition to the change in stable
dimensions.

\begin{theorem}\label{t:hypergen}
In the setting of Theorem~\ref{t:main}, suppose no exponent
vanishes. Then $x$ given $\Zed$ is exact dimensional of dimension
\[
                         d_s(\Zed)+d^u(\G).
\]
Here $d^u(\G)$ is the dimension of the point law conditioned on
$\G\vee P^0_{(-\infty,0]}$ for any adapted record $P^0$ as in
Section~\ref{s:back}. These conditional laws are supported on
local unstable graphs of histories. Their dimensions and the
dimensions of the successive fast classes are independent of
the record. For diffeomorphisms $d^u(\G)$ is the full stable dimension for the inverse dynamics
given $\G$. In both versions the increments along the unstable
flag, weighted by the corresponding positive exponents, sum
to $\hc$. An empty flag contributes zero.
\end{theorem}

For diffeomorphisms compare \cite[Theorem 2.13(1)]{BL}.
We retain the requirement that $\Zed$ contain the forward
environment. In particular, the theorem does not automatically
give the dimension of the unconditional marginal for a
correlated driving process. See Section~\ref{s:correlated}.

\begin{remark}
In the terminology of \cite{BRH}, the future and full
observations for diffeomorphisms recover the factor and sample
dimensions. Formula \eqref{eq:general} uses relative metric
entropy and ordinary conditional mutual information throughout.
It does not prescribe a difference of infinite partition
entropies as a definition of transverse entropy.
\end{remark}

\section{An inverse image estimate at \texorpdfstring{$C^1$}{C1}}\label{s:grid}

For a linear map $L$ let
\[
          v(L)=\sum_j\log^+\sigma_j(L)
              =\log\max_{0\le k\le\dim M}\|\wedge^k L\|.
\]
We prove Theorem~\ref{t:Cone} for every observation
\eqref{eq:Z}, with $\hf(\Zed)$ in place of $\hf$, under the
same global derivative moments. There is a useful finite-time
bound. Put $g=f_{c_{-1}}\circ\cdots\circ f_{c_{-n}}$. Then
\begin{equation}\label{eq:finite}
    n\big(\hf(\Zed)+\hc\big)
                \le C_M+\EE v(Dg^{-1}(x)).
\end{equation}
The constant does not depend on $n$ or the law of $g$.

Choose nested partitions $P_j$ of $M$ by coordinate cubes of
side $2^{-j}$. Use a finite cover by relatively compact chart
domains and assign each point to the first domain containing it.
The charts extend to slightly larger domains. Use half-open cubes
and keep the index of the domain. For a fixed diffeomorphism $g$
let $N_j(g,x)$ be the number of cells meeting $g^{-1}P_j(x)$.
Then
\begin{equation}\label{eq:nj}
  \limsup_j \log N_j(g,x)\le C_M+v(Dg^{-1}(x)).
\end{equation}
Indeed the cell at $x$ lies in a ball of radius $C2^{-j}$.
In normal coordinates at $g^{-1}x$, rescaling by $2^j$ puts its
inverse image inside the image of a fixed ball by $Dg^{-1}(x)$,
enlarged by a ball of radius $o(1)$. This ellipsoid has a cover
by at most $C'\prod_k\max(1,\sigma_k)$ unit balls, by gridding a
box in its principal axes. After rescaling back each ball, enlarged
by one more unit before rescaling, meets boundedly many cells in
each chart. This proves \eqref{eq:nj}. At every scale
$\log N_j$ is bounded by $C_M'+(\dim M)\log^+\|Dg^{-1}\|_\infty$,
using the full Lipschitz bound on a small connected ball.
One may use cells with compact closures in the count, increasing
a fixed constant. Equivalently one can count the open
enlargements of these ambient coordinate cubes to have measurable
upper bounds.

Let $P=P_j$, $V=P(x)$ and $W=P(x_{-n})$. Stationarity gives
$\sH(W\mid\Zed_{-n})=\sH(V\mid\Zed)$. Expanding the joint
entropy of $W,V$ gives the exact identity
\begin{equation}\label{eq:balance}
 \sI(\Zed_{-n};V\mid\Zed)+\sH(V\mid\Zed_{-n},W)
                    =\sH(W\mid\Zed_{-n},V).
\end{equation}
The second term on the left is at least the entropy rate of
$P(x)$ under $T^n$ relative to $\G$, by further conditioning on $\G$
and all the earlier observations at multiples of $n$.
As $j\to\infty$ this rate tends to $n\hc$, since the grids
generate the present point and the intermediate times can be
recovered from the environment and the points at multiples
of $n$. Here and below we use the conditional entropy theorem
for increasing generating sequences of partitions. It follows
also by approximating a finite partition in conditional entropy
by finite joins of translates of a grid and the conditioning
field. The power rule follows by grouping names into $n$-blocks.

The first term increases to $\sI(\Zed_{-n};x\mid\Zed)=n\hf(\Zed)$.
Indeed by the chain rule, at step $k$ we already know
$\Zed_{-k}$, so $x$ can be exchanged for $x_{-k}$ in the
information about $\Zed_{-k-1}$. This argument is valid with
infinite mutual informations. Finally the right side of
\eqref{eq:balance} is at most $\EE\log N_j(g,x)$, since
$\Zed_{-n}$ determines $g$. Use \eqref{eq:nj} and the integrable
upper bound for this fixed $n$ to obtain \eqref{eq:finite}.

Divide by $n$. By the multiplicative ergodic theorem,
$n^{-1}v(Dg^{-1}(x))$ converges almost surely to
$\sum_{i\le s}m_i|\lambda_i|$. Its uniform integrability follows
from domination by $\dim M$ times averages of translates of
$\log^+\|Df_c^{-1}\|_\infty$. This proves the bound.
In particular the $C^1$ argument controls the information
in the inverse step even when there is no finite-entropy
partition separating the values of the map.

\tocgroup{II. Information in a single layer}
\section{A likelihood for the previous observation}\label{s:information}

We now work abstractly on an invertible ergodic probability
space $(X,T,\bP)$. For an observation $\B$ write
$\bP_z^\B$ for conditional probability given $\B$ and
$Y_*\bP_z^\B$ for the induced law of a variable $Y$.
The same notation applies to an observation itself, realized by
a map to a standard Borel space. An observation is called
decreasing if $\B_1\subset\B$. The fields at negative times
then increase as time runs backwards. We say $\B$ generates
backwards if $\B_{-n}$ increase to all the information.

For decreasing observations $\B\subset\A$ consider
\begin{equation}\label{eq:compatible}
                  \A_{-1}=\B_{-1}\vee\A.
\end{equation}
Thus the present fine observation and the previous coarse
observation determine the previous fine one. We put
\[
             J(\B,\A)=\sI(\B_{-1};\A\mid\B).
\]
Conditional mutual information is the mean relative entropy
of the conditional joint law with respect to the product of
the two conditional marginals. Equivalently this $J$ is the
mean relative entropy of the laws of $\B_{-1}$ given $\A$
with respect to their versions given $\B$. We use the chain
rule in the additive, nonnegative form. It follows by factoring
joint densities over conditional laws and holds also with
infinite terms, by approximation by finite observations.
One can use the supremum over pairs of finite partitions of
the two observed spaces for mutual information conditional
on a fixed field.

\begin{lemma}\label{l:chain}
For three nested decreasing observations
$\B\subset\A\subset\F$ satisfying \eqref{eq:compatible} at
both steps,
\[
           J(\B,\F)=J(\B,\A)+J(\A,\F).
\]
For a pair satisfying \eqref{eq:compatible},
\begin{equation}\label{eq:block}
               \sI(\B_{-n};\A\mid\B)=nJ(\B,\A).
\end{equation}
If $J(\B,\A)<\infty$, then for almost every $z$
\begin{equation}\label{eq:pointRN}
 \frac1n\log
 \frac{d(\B_{-n})_*\bP_z^\A}
      {d(\B_{-n})_*\bP_z^\B}(\B_{-n}(z))
                  \longrightarrow J(\B,\A).
\end{equation}
\end{lemma}

\begin{proof}
Reveal $\A$ first inside $\F$. The remaining information
$\sI(\B_{-1};\F\mid\A)$ is $J(\A,\F)$ by
\eqref{eq:compatible}. Iteration of that identity gives
$\A_{-j}=\B_{-j}\vee\A$. On revealing the nested variables
$\B_{-1},\ldots,\B_{-n}$ in turn, the $j$th comparison,
starting with $j=0$, is between the laws of $\B_{-j-1}$
given $\A_{-j}$ and given $\B_{-j}$. This gives
\eqref{eq:block}. In the finite case all the indicated
absolute continuities hold. The product of these single-step
density ratios is the ratio in \eqref{eq:pointRN}, as one
sees by integration against the law given $\B$, successively
replacing the conditional transitions. The log of one ratio is integrable
under the true law, since its negative part has tail at most
$e^{-t}$ at level $t$ and its expectation is finite.
The pointwise ergodic theorem proves \eqref{eq:pointRN}.
\end{proof}

\subsection{The cost of adding a future record}

Let $P$ be a countable partition with $\sH(P)<\infty$ and put
$\D=P_{[0,\infty)}$, the record of all its observations at
times $j\ge0$. For any decreasing field $\B$ write
$\G_\B=\bigvee_{n\ge0}\B_{-n}$.

\begin{lemma}\label{l:ends}
One has
\begin{equation}\label{eq:ends}
 \sI(\B_{-1};\D\mid\B)
  =\sH(P_{-1}\mid\B_{-1},\D)-h(T,P\mid\G_\B).
\end{equation}
In general
\[
 \sI(\B_{-1};P_{[j,\infty)}\mid\B)
       =\sH(P_j\mid\B,P_{[j+1,\infty)})-h(T,P\mid\G_\B)\longrightarrow0 .
\]
\end{lemma}

\begin{proof}
On a finite window the mutual information on the left is
\begin{align*}
 &\sH(P_{[0,n]}\mid\B)-\sH(P_{[0,n]}\mid\B_{-1})\\
 &\qquad=\sH(P_{[0,n]}\mid\B)-\sH(P_{[1,n+1]}\mid\B)\\
 &\qquad=\sH(P_0\mid\B,P_{[1,n]})
          -\sH(P_{n+1}\mid\B,P_{[1,n]}).
\end{align*}
The last conditional entropy is
$\sH(P_0\mid\B_{-n-1},P_{[-n,-1]})$. Pass to the limit,
using finite entropy of $P$ and convergence of conditional
probabilities. For the second assertion apply the first to $P_j$.
For $j$ large the first term on the right is bounded
above by $\sH(P_0\mid\B_{-j},P_{[1,m]})$ for any fixed $m$.
First let $j$ and then $m$ tend to infinity. The resulting
upper limit is $h(T,P\mid\G_\B)$, using the reverse order
for the conditional entropy rate.
\end{proof}

For decreasing $\B\subset\A$ suppose
\begin{equation}\label{eq:branch}
      \A_{-1}\subset\B_{-1}\vee\A\vee P_{-1}.
\end{equation}
The discrete cost $F=\sH(\A_{-1}\mid\B_{-1},\A)$ is then at
most $\sH(P)$. In particular, $\B\vee\D\subset\A\vee\D$
satisfies \eqref{eq:compatible}.

\begin{proposition}\label{p:future}
With the preceding assumptions,
\begin{equation}\label{eq:future}
 J(\B\vee\D,\A\vee\D)+F+h(T,P\mid\G_\A)
              =J(\B,\A)+h(T,P\mid\G_\B).
\end{equation}
There is no finiteness requirement on $J(\B,\A)$.
The third term on the left vanishes if $\A$ generates backwards.
\end{proposition}

\begin{proof}
Write $L_\B=\sI(\B_{-1};\D\mid\B)$, and similarly for $\A$.
First,
\begin{align*}
 J(\B\vee\D,\A\vee\D)
    &=\sI(\B_{-1};\A\mid\B,\D)
          +\sI(P_{-1};\A\mid\B_{-1},\D),\\
 \sI(\B_{-1};\A\mid\B,\D)+L_\B
    &=J(\B,\A)+\sI(\B_{-1};\D\mid\A).
\end{align*}
For the remaining finite terms set
$F'=\sH(\A_{-1}\mid\B_{-1},\A,\D)$. The chain rule gives
\begin{align*}
 L_\A&=\sI(\B_{-1};\D\mid\A)+F-F',\\
 \sI(P_{-1};\A\mid\B_{-1},\D)
     &=\sH(P_{-1}\mid\B_{-1},\D)
            -\sH(P_{-1}\mid\A_{-1},\D)-F' .
\end{align*}
The second equality uses \eqref{eq:branch} to reveal
$\A_{-1}$ within the label $P_{-1}$. Substitute and apply
Lemma~\ref{l:ends} to both observations. All cancellations
involve finite quantities.
\end{proof}

For a pair satisfying \eqref{eq:compatible} with
$\G_\B=\G_\A$ we thus have
\begin{equation}\label{eq:nochange}
        J(\B\vee\D,\A\vee\D)=J(\B,\A).
\end{equation}
For the pair $\Zed\subset\U$ of Section~\ref{s:general},
the same computation instead gives a relative entropy rate
and a folding term. This distinction will be important at
the end of the flag.

\section{Forgetting the auxiliary record}\label{s:forget}

Identity \eqref{eq:nochange} compares entropies. To compare
dimensions we need a pointwise assertion. The record $\D$ may
carry infinite information and need not be constant, or even
locally constant, along the plaques of interest.

\subsection{A maximal estimate under the observed law}

We give a quantitative form of the comparison. It is useful
that the maximum is measured under the true law. The proof is
a likelihood version of the pathwise method for Doob's
$L\log L$ inequality. Compare Acciaio et al.~\cite{Doob}
and, for sharp dyadic bounds, Melas \cite{Melas}.

\begin{lemma}\label{l:price}
Let $P_*,Q_*$ be two probabilities and let
$(\mathcal H_j)_{j\ge0}$ be decreasing fields. Suppose the
restrictions satisfy $P_*|_{\mathcal H_j}\ll Q_*|_{\mathcal H_j}$
with densities $f_j$ and finite relative entropies
$D_j=\EE_{P_*}\log f_j$. Set
\[
   X_m=\EE_{P_*}\sup_{j\ge m}\log^+ f_j,\qquad
   Y_m=\EE_{P_*}\sup_{j\ge m}\log^- f_j
      \quad\text{where }\log^-u=\max(0,-\log u).
\]
These expectations are finite. For either $z=X_m$ or $z=-Y_m$,
\begin{equation}\label{eq:price}
       z>-1,\qquad z-\log(1+z)\le D_m .
\end{equation}
The bounds are sharp separately. In particular
\[
  X_m\le D_m+\sqrt{D_m^2+2D_m},\qquad
  Y_m\le \sqrt{2D_m}.
\]
\end{lemma}

\begin{proof}
Start at $N+1$ with $Z_{N+1}=0$, and proceed through
$j=N,\ldots,m$. At each step take an
$\mathcal H_j$-measurable $Z_j$ between $Z_{j+1}$ and
$\log f_j$. Use bounded $Z_j$ for now, with $\log0=-\infty$
allowed at an endpoint. Write $u_j=Z_j-Z_{j+1}$. Then
\[
    e^{Z_j}-e^{Z_{j+1}}=e^{Z_j}(1-e^{-u_j})
              \le f_j(1-e^{-u_j})\le f_j u_j.
\]
Indeed a positive increment has $e^{Z_j}\le f_j$ and a
negative one has the opposite inequality. Integrate with
respect to $Q_*$ and sum. For $z=\EE_{P_*}Z_m$ this gives
\[
              \exp(z-D_m)\le\EE_{Q_*}e^{Z_m}\le1+z .
\]
The first inequality is Jensen's inequality under $P_*$
applied to $e^{Z_m}/f_m$. It only needs absolute continuity
in the stated direction. Keeping the middle estimate on
increments and using concavity over the $k=N-m+1$ times
and all samples gives the sharper finite bound
\begin{equation}\label{eq:finiteprice}
                     \exp(z-D_m)\le1+k(1-e^{-z/k}).
\end{equation}

Take $Z_j=\max(Z_{j+1},\min(b,\log f_j))$ throughout, or
$Z_j=\min(Z_{j+1},\max(-b,\log f_j))$ throughout.
Let $b,N$ tend to infinity. The admissible $z$ in
\eqref{eq:price} form a compact interval inside $(-1,\infty)$,
so monotone convergence proves the assertion for both extrema.
The explicit estimates follow by integrating $t/(1+t)$
from $0$ to $z$, using $1+t\le 1+z$ for $z\ge0$ and
$1+t\le1$ for $z\le0$ on the respective intervals.

For optimality choose $0<c<1<r$ or $0<r<1<c$.
Run a nonnegative martingale under $Q_*$ from 1. From a
current record $r^a$ go to $r^{a+1}$ with probability
$p=(1-c)/(r-c)$ and otherwise stop at $cr^a$.
For a fixed horizon $N$, stop also at the last record if
still active. Use the terminal value as density and take
the fields in reverse order, starting with the terminal
field and repeating the trivial field after reaching it.
The number of successive records after the initial one
under $P_*$ has tail $(pr)^a$ for $0\le a\le N$.
Consequently, for $z=X_0$ when $r>1$, and $z=-Y_0$
when $r<1$, as $N\to\infty$
\[
       z\to\frac{pr}{1-pr}\log r,\qquad D_0-z\to\log c .
\]
Sending $r\to1$ gives $z\to1/c-1$ and equality in the
limit, at every nonzero target $z>-1$. The trivial pair
handles zero.
\end{proof}

\begin{corollary}\label{c:diagonal}
Suppose $D_j\to0$. Let $T$ preserve a probability and let
$\pi$ have law $P_*$ there. Then
\[
        \frac1n\sum_{j=0}^{n-1}
              |\log f_j(\pi(T^jz))|\longrightarrow0
                     \qquad\text{a.s. and in }L^1 .
\]
\end{corollary}
\begin{proof}
For fixed $m$, bound the terms from $j=m$ on by
translates of $\sup_{k\ge m}|\log f_k|\circ\pi$.
This has mean at most $X_m+Y_m\to0$. The ergodic theorem
gives an upper bound by its expectation conditional on the
invariant field. These bounds decrease to zero almost surely.
The $L^1$ assertion also follows directly by averaging means.
\end{proof}

\subsection{The cost of conditioning on the record}

\begin{proposition}\label{p:forget}
For every decreasing $\B$,
$(\B_{-n})_*\bP_z^{\B\vee\D}\ll(\B_{-n})_*\bP_z^\B$
for almost all $z$ and every $n$, and
\begin{equation}\label{eq:forget}
   \frac1n\log
   \frac{d(\B_{-n})_*\bP_z^{\B\vee\D}}
        {d(\B_{-n})_*\bP_z^\B}(\B_{-n}(z))\longrightarrow0
          \qquad\text{almost surely}.
\end{equation}
\end{proposition}

\begin{proof}
Work on the space of triples $(\B,\B_{-1},\D)$ with their
true law $P_*$ and with reference law $Q_*$ obtained by making
the last two coordinates conditionally independent given the
first, keeping their conditional marginals. By
Lemma~\ref{l:ends} the density $f=dP_*/dQ_*$ exists and
$\int f\log^+ f\dd Q_*<\infty$. Write
\[
       f_j=\EE_{Q_*}[f\mid\B,\B_{-1},P_{[j,\infty)}].
\]
This is also the density of the law of $\B_{-1}$ given
$\B,P_{[j,\infty)}$ with respect to that given $\B$, read at
the observed value. By Lemma~\ref{l:ends},
\[
       D_j=\EE_{P_*}\log f_j
        =\sI(\B_{-1};P_{[j,\infty)}\mid\B)\longrightarrow0 .
\]
Reveal $\B_{-n}$ in order as in Lemma~\ref{l:chain}.
At step $j$ the comparison is between the laws of $\B_{-j-1}$
given $\B_{-j},\D$ and given $\B_{-j}$. Relative to time $-j$
the record starts at time $j$. Thus the log density in
\eqref{eq:forget} is
\[
                      \sum_{j=0}^{n-1}\log f_j(T^{-j}z),
\]
where the functions are pulled back from the triple space.
Corollary~\ref{c:diagonal} in reverse time proves the
claim, even for the sum of the absolute log increments.
\end{proof}

\subsection{Comparison on grids}\label{s:neighbour}

We record two uses of finite grids. For convenience, use a smooth
embedding of $M$ in Euclidean space and ambient dyadic cubes.
The distances are locally bi-Lipschitz equivalent. Write $Q_j(y)$
for the cube at level $j$ containing $y$ and $Q^*$ for a cube
together with all its neighbours, including diagonal neighbours.
For any probability $m$ and $m$-almost every $y$,
\begin{equation}\label{eq:gridpoint}
        m(Q_j(y)^*)\le e^{o(j)}m(Q_j(y)).
\end{equation}
The probability of violating the estimate with $e^{\eps j}$
is at most $C e^{-\eps j}$ by bounded multiplicity.
This works for conditional laws as well. The lower and upper
local dimensions of a sampled law therefore equal the lower and
upper limits of $-\log m(Q_j(y))/(j\log2)$, by the inclusions
between balls, cubes and enlarged cubes. In particular both
dimensions can only decrease almost surely under finer
conditioning. Indeed if $m'$ is the finer conditional law
and $m$ the coarser one, then for the sampled $y$
\begin{equation}\label{eq:easy}
        m'(Q_j(y))\ge e^{-\eps j}m(Q_j(y))
\end{equation}
eventually. Sum over the bad cubes at fixed finer data and
apply Borel--Cantelli. These arguments hold also in Euclidean
space without a bound on the support.

\begin{lemma}\label{l:approx}
Let $m,m'$ be the laws of a Euclidean variable $y$ given
two nested observations, in order from coarser to finer.
Suppose there are approximations $y_n$ with
$|y_n-y|\le e^{-\alpha n}$ eventually almost surely, for
some $\alpha>0$. Let $m_n,m_n'$ be their corresponding
conditional laws. Suppose that, eventually almost surely,
the sample of $y_n$ belongs to the absolutely continuous part
of $m_n'$ relative to $m_n$, with density at most $e^{o(n)}$.
Then at the sampled $y$,
\[
                  \log m'(Q_j(y))-\log m(Q_j(y))=o(j)
                     \qquad\text{almost surely}.
\]
The hypothesis on the approximations also suffices with the
density test performed before mapping a common observation
to $y_n$ by a function known to the coarser data.
\end{lemma}

\begin{proof}
Choose $n=\lceil Kj\rceil$ with $K\alpha>\log 2$. Call a
sample good at $j$ if the approximation bound holds and
the indicated density test passes at threshold $e^{\eps j}$.
On fixing the finer data the probability of good samples
with $y\in Q$ is at most $e^{\eps j}m_n(Q^*)$ for each
level-$j$ cube $Q$. This follows by integration over
$y_n\in Q^*$, or its preimage for the last assertion.
For cubes with $m'(Q)>e^{2\eps j}m_n(Q^*)$, sum the resulting
upper bound $e^{-\eps j}m'(Q)$ and use Borel--Cantelli.
Almost every sample is eventually good. Also
$m_n(Q_j(y)^*)\le e^{\eps j}m(Q_j(y))$ eventually almost
surely by the same bounded multiplicity proof as
\eqref{eq:gridpoint}, since $m_n$ is a probability known
to the coarser data. Combine this with \eqref{eq:easy}.
\end{proof}

\begin{lemma}\label{l:transfer}
Under the hypotheses of Proposition~\ref{p:forget}, let $y$ be
a Euclidean observation. Suppose for some $\alpha>0$ that
along almost every sample, eventually the possible values of $y$
given $\B_{-n}$ have essential diameter at most $e^{-\alpha n}$.
Then the lower and upper local dimensions of the sampled law
of $y$ given $\B$ are unchanged on also conditioning on $\D$.
\end{lemma}

\begin{proof}
Approximate $y$ by a coordinatewise median given $\B_{-n}$.
The error is eventually at most a fixed multiple of
$e^{-\alpha n}$. Use the last assertion of Lemma~\ref{l:approx}
with the likelihood \eqref{eq:forget}, decreasing $\alpha$
slightly, and then use \eqref{eq:gridpoint}.
\end{proof}

\section{Dimensions from likelihoods}\label{s:transverse}

We give two estimates for decreasing observations
$\B\subset\A$ satisfying \eqref{eq:compatible}. We begin
with the estimate that bounds $J(\B,\A)$ itself. It can be
used before absolute continuity is known.

\subsection{A transverse coordinate}

Let $Y$ take values in $\R^m$ with
$\B\vee Y=\A$. Suppose there is a nonnegative integrable
$L(z)$ such that for almost every $z$ and
$\bP_z^{\B_{-1}}$-almost every $z'$,
\begin{equation}\label{eq:pull}
  |Y(T^{-1}z')-Y(T^{-1}z)|
           \le e^{L(z)} |Y(z')-Y(z)|.
\end{equation}
Put $m_z=Y_*\bP_z^\B$ and $l_z=Y_*\bP_z^{\B_{-1}}$.
The notation $l_z$ uses $Y$ at the \emph{current} time.

\begin{proposition}\label{p:ball}
With $J=J(\B,\A)$ one has, almost surely,
\[
                J\le(\EE L)\,\mi_{m_z}(Y(z))
                    \le m\,\EE L .
\]
\end{proposition}

\begin{proof}
Use open balls and set
\[
             R(z,t)=\frac{l_z(B(Y(z),t))}
                                {m_z(B(Y(z),t))}.
\]
Both masses are positive at the sampled point simultaneously
for all positive radii, almost surely. For a fixed pair of
conditional laws, the differentiation theorem for the ratio
of $m_z$ to $l_z$, applied at $l_z$-typical points, gives a
limit $R(z,0)$ as $t\downarrow0$. It is the usual density on
the absolutely continuous part of $l_z$ and is infinite on
its singular part. Consequently
\begin{equation}\label{eq:ratioJ}
                \EE\log R(z,0)=J,
\end{equation}
since $\sI(\B_{-1};Y\mid\B)=J$. The interpretation on singular
parts is needed here.

The negative parts of the log ratios have an integrable
common majorant. For any two fixed probability measures $l,m'$
on $\R^m$,
\[
 l\{y:\ \exists t>0,\ l(B(y,t))<e^{-u}m'(B(y,t))\}
                  \le C_m e^{-u}.
\]
Cover the indicated centres by witnessing balls of bounded
multiplicity using the Besicovitch covering theorem, first
bounding both centres and radii. Integrate the resulting
estimate for the fixed pair $l_z,m_z$ over $\B_{-1}$. Suprema
and infima over open balls can use positive rational radii
by continuity from below. In particular, for $h>0$ the
functions
\[
         b_h(z)=\min\left(h,\inf_{0<t<1/h}\log R(z,t)\right)
\]
are integrable and increase to $\log R(z,0)$ as $h\to\infty$.

Fix $\eps>0$. For $0\le k\le n$ choose radii
\[
 t_k=\exp\left(-n(\EE L+\eps)
                    +\sum_{j=0}^{k-1}L(T^{-j}z)\right).
\]
Their maximum tends to zero by the ergodic theorem. At time
$-k$ the numerator of $R(T^{-k}z,t_k)$ is at most
$m_{T^{-k-1}z}(B(Y(T^{-k-1}z),t_{k+1}))$ by
\eqref{eq:pull} and stationarity of conditional probabilities.
Multiplying and using the terminal mass bound one gives
\[
 -\log m_z(B(Y(z),t_0))
       \ge\sum_{k=0}^{n-1}\log R(T^{-k}z,t_k)
       \ge\sum_{k=0}^{n-1} b_h(T^{-k}z)
\]
for large $n$. The initial radii are a geometric progression.
Apply the ergodic theorem, then let $h$ increase to infinity.
By \eqref{eq:ratioJ}, $(\EE L+\eps)\mi_{m_z}(Y(z))\ge J$.
The sampled lower dimension is at most $m$ almost surely,
as follows, for instance, by counting cubes in each bounded
region. Let $\eps\downarrow0$.
\end{proof}

\subsection{Two bounds on an increment}

Let $x$ now be an observation in a compact Riemannian manifold.
Suppose its conditional lower and upper local dimensions given
$\B$ and $\A$ are almost surely constant. Denote these by
$\mi_\B,\ma_\B,\mi_\A,\ma_\A$. The following comparison is
local to one pair of observations.

\begin{proposition}\label{p:bounds}
\leavevmode
\begin{enumerate}
\item Under the assumptions of Proposition~\ref{p:ball},
if on almost every $\B$-atom $Y$ is a Lipschitz function of
$x$ on a conditional set of full measure, then
\[
          J(\B,\A)\le(\EE L)(\mi_\B-\mi_\A).
\]
The Lipschitz constant can depend on the atom.
\item Suppose $J(\B,\A)<\infty$. If $x_*\bP_z^{\B_{-n}}$
has essential diameter at most $e^{-cn}$ eventually almost
surely, for some $c>0$, then
\[
           c(\ma_\B-\ma_\A)\le J(\B,\A).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
For the first part it suffices to prove
$\mi_\B\ge u+v$ when $u$ and $v$ are strictly below the
almost sure lower bounds for the dimensions of $Y$ given
$\B$ and of $x$ given $\A$, respectively. At a zero
bound take the exponent zero.
Fix the coarse observation and write $m$ for the law of $Y$
and $m_y'$ for the law of $x$ given also $Y=y$. Exhaust a
set of full mass by sets with
\[
 m(B(y,t))\le Kt^u,\qquad m_y'(B(x,t))\le Kt^v
                             \quad(0<t<1)
\]
for fixed increasing $K$. Restrict the law of $x$ to one such
set. A radius-$t$ ball centred there meets only fibres with
$y$ in a ball of radius $(1+\Lip Y)t$ about the projected
centre. In each contributing fibre use one point of the
restricted set in the ball and radius $2t$. The restricted
mass is $O(t^{u+v})$. Differentiation transfers this lower
dimension to the original measure at almost every point of
the restriction. This proves the assertion by
Proposition~\ref{p:ball}.

For the second part let $r_n=e^{-cn}$, $J=J(\B,\A)$ and
fix $\eps>0$. Let $\Gamma_N$ consist of the samples for which
for every $n\ge N$ the diameter bound holds and the density in
\eqref{eq:pointRN} is at most $e^{n(J+\eps)}$. The sets
increase to full measure. For almost every $z$ put
$\alpha=\bP_z^\A$, $\vartheta=\bP_z^\B$, $p=x(z)$.
For some $N$ depending on the sample and all large $n$,
\begin{equation}\label{eq:positive}
   \alpha\{z'\in\Gamma_N:d(x(z'),p)<r_n\}
                  \ge\tfrac12(x_*\alpha)(B(p,r_n)).
\end{equation}
Indeed the probability of $\Gamma_N$ given $\A,x$ increases to
one. Apply differentiation to each of the projected restrictions
within the fine conditional law.

On the space of values of $\B_{-n}$ take the event that the
corresponding conditional point law gives mass one to
$B(p,2r_n)$. The samples on the left of \eqref{eq:positive}
satisfy it up to a null set. To justify the use of the random
centre $p$, note that $x(z')$ belongs to the support of its
own $\B_{-n}$-conditional law simultaneously for all $n$,
on one set of full measure. This is also true inside almost
every fine conditional. The density comparison bounds the left
side by $e^{n(J+\eps)}(x_*\vartheta)(B(p,2r_n))$.
Taking upper limits of the negative logarithms divided by
$cn$ on the resulting mass inequality and then letting
$\eps\downarrow0$ proves the second part.
\end{proof}

\tocgroup{III. Geometry in a common sequence of charts}
\section{Local coordinates and inverse branches}\label{s:charts}

We now prepare the geometry for Theorem~\ref{t:main}.
All constructions take place on invariant sets of full measure.
In the case with folding, points on the same local sheet
must follow compatible inverse branches. We deal with this
requirement first.

\subsection{A branch observation}

In the diffeomorphism case take $Q$ to be constant.
In case \ref{v:fold} we construct a countable observation
$Q(c,x)$ of finite entropy and a positive radius $\rho(z)$
with tempered reciprocal. They have the following properties.
\begin{enumerate}
\item\label{it:branch} Given $c,Q(c,x),f_c x$, the point $x$
is determined. Moreover, any point at distance at most $\rho(z)$
from $x$ and any point with the same $c,Q$ as $x$ that have
the same image must coincide.
\item\label{it:neighbour} For almost every $z$ and any $a>0$
there is $\eta>0$ such that
$d(y_j,x_j)<\eta e^{-aj}$ for all $j\ge0$ along the same
environment implies equality of the entire future $Q$-names.
\end{enumerate}

Here are details. Use $K(c)\ge 2$ bounding the $C^{1+\beta}$
norm, with $\log K$ integrable, and put
$m(c,x)=\min(1,\sigma_{\min}(Df_c(x)))$.
In a small fixed domain the latter varies by at most
$C K^C d(x,y)^\beta$. At points with $m>0$ there is an
injectivity radius for $f_c$ at least $(m/(C K))^{C'}$ for
fixed system constants $C,C'$. Indeed first restrict the
source ball so its image is in a target chart. Then make
the variation of the derivative in coordinates less than
half the least expansion at the centre and integrate on
segments. Smooth coordinate changes on the compact manifold
cost at most fixed powers of $K$.

Record
\[
 j=\lceil\log K(c)\rceil,\qquad
 k=\lfloor-\log m(c,x)+\theta\rfloor,
              \qquad 0<\theta<1 .
\]
Use an extra symbol on the null critical set. For these indices
take a translated Euclidean grid after the fixed embedding of
$M$, of mesh $\exp(-C_0(j+k+1))$, with $C_0$ sufficiently large.
Include the cell in $Q$. The grid diameter in $M$ is smaller
than half the preceding injectivity radius. Take $\rho$ to
be half the stated lower bound for that radius.
The indices have finite mean, hence finite entropy by comparison
with geometric probabilities. The conditional log counts of
cells are $O(j+k+1)$, which proves $\sH(Q)<\infty$. This proves
\ref{it:branch}, including measurable recovery by the Borel
inverse theorem.

To see \ref{it:neighbour}, choose $\theta$ uniformly and the
grid translations uniformly modulo their meshes. For every
$\tau>0$, along almost every trajectory the position in the
$k$-bin and in every grid direction is eventually at relative
distance at least $e^{-\tau n}$ from the boundary at time $n$,
and avoids the boundaries at every time. This follows by
Borel--Cantelli in the auxiliary choices and Fubini. Fix
choices working for a sequence $\tau\downarrow0$.
Along the orbit $j_n+k_n=o(n)$ and $K(c_n),m(c_n,x_n)^{-1}$
are subexponential. For $d(y_n,x_n)\le e^{-an}$ the change in
$-\log m$ is at most $e^{-a\beta n+o(n)}$, and the displacement
in mesh units after agreement of the indices is at most
$e^{-an+o(n)}$. Thus the labels agree eventually, uniformly
for such displacements. Shrink $\eta$ to handle the finite
initial segment. This proves \ref{it:neighbour}. In particular
$\fold(\Zed)\le\sH(Q)$, since $\Zed_{-1}$ includes $c_{-1}$.

\subsection{Tempered coordinate sizes}

We verify the assertion about the inverse norm in
Section~\ref{s:local}. In normal coordinates the inverse map
at $x_1$ has domain radius at least $K^{-C}$ and derivative
H\"older constant at most $K^C$, where
$K=C(2+\|f_c^{-1}\|_{C^{1+\beta}}+\|Df_c(x)\|)$.
On a smaller ball of radius $K^{-C'}$ its derivative is
within $1/(2K)$ of the derivative at zero. Its image contains
a ball of radius $K^{-C'}/(2K)$ by the lower Lipschitz bound
and openness. The local inverse there has derivative bounded
by $2K$. The identity for a difference of inverse matrices
then gives a derivative H\"older bound by another fixed power
of $K$. This yields the required local estimates.

Use the Euclidean spaces $V_j=\R^{m_j}$ with the maximum
of the block norms on $V=\bigoplus V_j$.
Fix $\eps>0$ sufficiently small relative to the spectral gaps,
the nonzero exponents, the margins in \eqref{eq:cuts} and
$\beta$. The perturbation size $\delta>0$ below can be taken
arbitrarily small after fixing $\eps$.

\begin{lemma}\label{l:charts}
There are measurable charts $\Phi_z$ on the unit ball of $V$
centred at $x(z)$, a function $\ell(z)\ge1$ with
$\ell(T^jz)\le\ell(z)e^{\eps|j|}$, and global maps
\[
       g_z(v)=A_z v+R_z(v),\quad R_z(0)=0,\quad
       \Lip R_z+[DR_z]_\beta\le\delta,
\]
where $A_z$ is block diagonal with all singular values on
$V_i$ in $[e^{\lambda_i-\eps},e^{\lambda_i+\eps}]$.
Here $[\,\cdot\,]_\beta$ is the H\"older seminorm.
The charts are $1$-Lipschitz with inverse Lipschitz constant
at most $\ell(z)$ and their images contain the ball of
radius $1/\ell(z)$ at $x(z)$. In the folding case their
images lie in the ball of radius $\rho(z)$.
There is $0<d_*<1$ independent of $z$ such that
\[
             f_c(\Phi_z v)=\Phi_{Tz}(g_z v)
                              \qquad (\|v\|\le d_*).
\]
The $g_z$ are diffeomorphisms with uniformly Lipschitz inverses.
\end{lemma}

\begin{proof}
We recall the rescaling argument. For a small $\tau>0$,
use the Oseledets splitting of the two-sided derivative
cocycle and on each summand use the square norm
\[
        \sum_{n\in\Z}\|A^{(n)}(z)v\|^2
                           e^{-2\lambda_i n-2\tau|n|}.
\]
Here $A^{(n)}$ denotes the original derivative cocycle,
using inverses along the sampled history at negative times.
The multiplicative ergodic theorem gives convergence, and
shifting the sum gives rates $\lambda_i\pm\tau$.
Choose measurable isometries from the Euclidean blocks to
these spaces. Their sum, multiplied by a fixed small constant,
is a map $P_z:V\to T_xM$ of norm at most $1/4$.
Its inverse has tempered norm. In detail the ratio of
$\|P_{Tz}^{-1}\|$ to $\|P_z^{-1}\|$ and its reciprocal are
bounded by a constant times
$1+\|Df_c(x)\|+\|Df_c(x)^{-1}\|$, by the block bounds.
The log ratio is an integrable coboundary of a finite
measurable function and hence has mean zero, by the ergodic
theorem and convergence in probability of its averages
to zero. Apply the ergodic theorem in both directions.

Take $\Phi_z(v)=\exp_x(h_zP_zv)$. We may prescribe any tempered
lower bound on $h_z^{-1}$ and keep
$e^{-\tau}\le h_{Tz}/h_z\le e^\tau$ by replacing the lower bound
$K_z\ge1$ by $\sup_{j\in\Z}K_{T^jz}e^{-\tau|j|}$.
Choose the sizes so normal coordinates are uniformly valid,
the asserted Lipschitz upper bound holds and, if needed,
the images lie in the required injectivity balls. In the
rescaled coordinates the block derivative has rates
$\lambda_i\pm2\tau$. On the unit ball the derivative
H\"older constant is at most
\[
               C\|P_{Tz}^{-1}\| L(z) e^\tau h_z^\beta .
\]
Here one first uses the linear rescaling of the full target
normal coordinates, allowing values outside the unit ball.
This bound can be made arbitrarily small. Multiply the nonlinear
remainder by a fixed smooth cutoff equal to one near zero and
supported inside the unit ball. This gives the desired $R_z$
with global bounds. Take $2\tau<\eps$. The global inverse
exists by the contraction mapping theorem applied after the
inverse linear part. Choose $d_*$ so that the cutoff is one
and all outputs are inside the unit ball there. The required
$\ell$ follows by taking a slow majorant of a fixed multiple
of $\|P_z^{-1}\|/h_z$. The preceding majorants are tempered,
as is seen by bounding $K_{T^jz}$ by $C(z,\eta)e^{\eta|j|}$
for arbitrarily small $\eta>0$.
\end{proof}

\section{Fast classes by a weighted equation}\label{s:fast}

Here we give a direct construction of the transverse coordinates.
We use the same argument later with time reversed. Fix a chart
orbit as in Lemma~\ref{l:charts} and write $g_j=g_{T^jz}$ for
$j\ge0$. For now these are global maps on the vector space.
A trajectory starting at $x$ is denoted by $x_j$, with $x_0=x$.
All distances in this section use the maximum block norm.

\subsection{Prescribing one coordinate}

Split the blocks into the faster ones $U$ and the remaining
ones $V'$, and write
\[
 g_j(u,v)=(A_j u,B_j v)+R_j(u,v),\qquad
 \|A_j\|\le a,\quad \|B_j^{-1}\|\le 1/b,\quad a<b.
\]
The superscripts $U,V'$ denote the two components. Take
$a+\delta<r<b-\delta$. Say that two points are together at
rate $r$ if $\sup_{j\ge0}r^{-j}\|x_j-y_j\|$ is finite.

\begin{lemma}\label{l:solve}
For any $x$ and $u\in U$, there is a unique $y$ together with
$x$ at rate $r$ with $y^U=u$. In fact
\begin{equation}\label{eq:sharp}
                    \|y_j-x_j\|\le r^j\|u-x^U\| .
\end{equation}
The equivalence relation and the point selected are the same
for all such $r$.
\end{lemma}

\begin{proof}
Write $w_j=y_j-x_j$ and
$\Delta_j(w)=R_j(x_j+w)-R_j(x_j)$. On the Banach space of
sequences of finite norm $\sup_j r^{-j}\|w_j\|$, use these
updates with the old sequence on the right
\begin{align}
  w_0^U&=u-x^U, &
  w_{j+1}^U&=A_j w_j^U+\Delta_j(w_j)^U,\nonumber\\
  w_j^{V'}&=B_j^{-1}(w_{j+1}^{V'}-\Delta_j(w_j)^{V'}).
                  \label{eq:update}
\end{align}
The Lipschitz constant is at most
$\max((a+\delta)/r,(r+\delta)/b)<1$. The ball of radius
$\|u-x^U\|$ maps into itself. This proves existence, uniqueness
and \eqref{eq:sharp}. For two different weights the sequence
space for the smaller embeds into the other, so uniqueness
identifies the solutions.
\end{proof}

We use three consequences.
\begin{enumerate}
\item The distance of two points together at the specified
rate is exactly the norm of the difference of their $U$
coordinates. The classes are graphs. They are carried onto
the corresponding classes for the shifted sequence, since
one can discard or restore a finite initial segment.
\item The class for a cut after block $i$, denoted by
$W^i(x)$ in these charts, has
\[
       \|x_j-y_j\|\le e^{(\lambda_i+2\eps)j}\|x-y\|
                     \quad(y\in W^i(x)).
\]
Here $\delta$ is small compared with the margins left by
$\eps$. Put $W^p(x)$ equal to the whole space and
$W^0(x)=\{x\}$. The classes are nested. For example if
$\lambda_i<0$, the relation for cut $i$ can equivalently
be tested using the weight $e^{-a_i+\eps}$, for small $\eps$.
\item For a cut after a negative exponent the graph is $C^1$.
Indeed for $r<1$ the update on the weighted space is $C^1$
in the sequence and the prescribed coordinate. The remainder
after linearizing the perturbation is bounded at coordinate
$j$ by $C\|h_j\|^{1+\beta}$ for an increment $h$. In the
weighted norm this gives $O(\|h\|_r^{1+\beta})$, with a
similar bound for continuity of the derivative. The derivative
in the sequence variable has norm less than one, so the
implicit function theorem applies. At the zero orbit the graph
has the prescribed tangent block space since $DR_j(0)=0$.
\end{enumerate}
All the graphs and the selections are measurable in their
data, as seen by iteration of \eqref{eq:update} starting
from zero and taking limits in each coordinate.

\subsection{The transverse coordinate and its modulus}

Fix a block $i$ with $l=\lambda_i\le0$. We need the quotient of
$W^i$ by $W^{i-1}$. Let $P_i$ be projection to the $i$th block.
For $i=1$ set $H=P_1$. For $i>1$, cut \emph{before} block
$i$ and write $U$ for the first $i-1$ blocks. Put
\[
      f=\lambda_{i-1},\quad a=e^{f+\eps},\quad
      b=e^{l-\eps},\quad r=e^{f+2\eps},\quad t=e^{l+2\eps}.
\]
Let $R(x)$ be the representative of $W^{i-1}(x)$ with zero
$U$-coordinate. This use of $R$ without an index is distinct
from the perturbations $R_j$. Define $H(x)=P_i R(x)$.
If $x,y$ belong to the same $W^i$ class, so do $R(x),R(y)$,
and therefore
\begin{equation}\label{eq:transverse}
   |H(x)-H(y)|=\|R(x)-R(y)\|,\qquad
   H(x)=H(y)\ \Longleftrightarrow\ y\in W^{i-1}(x).
\end{equation}
For $i=1$ the same applies with $R(x)=x$.

\begin{proposition}\label{p:Lip}
On each $W^i$ class restricted to $\|x^U\|\le1$, the
Lipschitz constant of $H-P_i$ can be made arbitrarily small
by taking $\delta$ sufficiently small. More precisely, for
$i>1$, choose
\begin{equation}\label{eq:choose}
             \max(r,r^\beta t)<s'<b.
\end{equation}
Then a bound is $2\delta/(b-s')$ when
$a+2\delta<s'<b-2\delta$. In particular, if $H'$ denotes
the coordinate for the next chart, for $x,y\in W^i(0)$
of norm at most one,
\begin{equation}\label{eq:stepLip}
        |H'(g_0x)-H'(g_0y)|\ge
                             e^{l-3\eps}|H(x)-H(y)|.
\end{equation}
\end{proposition}

\begin{proof}
The choice \eqref{eq:choose} is possible because $f<0$ and
$\eps$ is small. It is here that the H\"older exponent enters.
Put $D=\|x-y\|$. The trajectories satisfy
$\|x_j-y_j\|\le t^jD$. Compare the solutions $w_j,\tilde w_j$
to \eqref{eq:update} based at $x,y$ with prescribed coordinate
zero. Write $e_j=w_j-\tilde w_j$. The two nonlinear terms
differ by at most
\begin{equation}\label{eq:parallel}
 \delta\|e_j\|+\delta\|\tilde w_j\|^\beta\|x_j-y_j\|
              \le\delta\big(\|e_j\|+(s')^jD\big).
\end{equation}
For the second term integrate the derivative of
$v\mapsto R_j(v+\tilde w_j)-R_j(v)$ on the segment from
$x_j$ to $y_j$. This uses $\|\tilde w_j\|\le r^j$ from
\eqref{eq:sharp}.

Now $M=\sup_j(s')^{-j}\|e_j\|$ is finite since $s'>r$.
The three updates give
\[
 M\le\max\left(D,\frac{aM+\delta(M+D)}{s'},
                        \frac{s'M+\delta(M+D)}b\right).
\]
If $M>D$ all terms on the right are strictly smaller than
$M$. Thus $M\le D$. Taking the supremum for the $V'$ part
alone gives
\[
             (b-s')\sup_j(s')^{-j}\|e_j^{V'}\|
                              \le 2\delta D .
\]
At $j=0$ this gives the asserted estimate.

For \eqref{eq:stepLip} replace the two inputs by $R(x),R(y)$,
which leaves both transverse distances unchanged. The initial
difference has norm $|H(x)-H(y)|$ by \eqref{eq:transverse}.
After one step the $i$th component has norm at least
$(b-\delta)|H(x)-H(y)|$, while the full difference has norm
at most $t|H(x)-H(y)|$. Both new $U$ coordinates have norm
at most $2\delta$ since by \eqref{eq:sharp} the starting
representatives have norm at most two. Apply the first estimate in the new chart and
take $\delta$ small. For $i=1$ use just the first block
estimate with $b=e^{l-\eps}$.
\end{proof}

\section{Plaques determined by forward data}\label{s:plaques}

We construct a fixed family of decreasing observations. The
charts used to prove their properties may depend on a whole
history. The observations themselves use only $(c,x)$ in
addition to $\Zed$. This distinction is important when some
of the driving variables have continuous distributions.

\subsection{The local structure}

For this construction fix one sufficiently small $\eps_0$
and the charts of Lemma~\ref{l:charts} for that accuracy.
For $i\le s$, at any regular $z$, a sufficiently small
$D_i^c$-ball about $x$ is contained in the image of $W^i(0)$
of the chart at $z$. In fact if
$\ell(z)D_i^c(x,y)<d_*/2$, the coordinates of $y_n$ in the
successive charts have norm at most
\[
                  \ell(z)D_i^c(x,y)e^{(-a_i+\eps_0)n}.
\]
They follow the globalized dynamics. By the choice of the
cut in \eqref{eq:cuts} this gives membership in $W^i(0)$.
Conversely a vector of that graph of norm less than $d_*$
has an orbit of norm at most its initial norm times
$e^{(\lambda_i+2\eps_0)n}$, so it represents an actual orbit.
In particular, on such small balls
\begin{equation}\label{eq:short}
                   d(x,y)\le D_i^c(x,y)\le\ell(z)d(x,y).
\end{equation}
The same comparison holds between two points on this local
graph in the chart, by Lemma~\ref{l:solve}. These are $C^1$
plaques with the stable tangent spaces. Choices of the
separating rates in \eqref{eq:cuts} give the same local pieces
as germs, by using charts with accuracy small enough for both
choices. For diffeomorphisms, any point in the finite-distance
class eventually enters such a graph, since its $D_i$ distance
at time $n$ decays at least as $e^{-a_i n}$ and chart sizes
are tempered. Thus these are the usual local pieces of the
immersed stable manifolds.

\subsection{A common return set}

Assume $s>0$. Work with Polish models of the standard Borel
spaces. By Lusin's theorem choose a positive-measure compact
set $K_0$ of regular histories on which $\ell\le L_0$, and
the environment, the point and the sequence of all the forward
maps in the uniform topology depend continuously on the history.
Take $r>0$ so small that $4L_0r<d_*/2$ and $4r<1$.
Localize $K_0$ to a compact subset $K$ of positive measure
with points in a ball about some $o\in M$ of radius $b_0$,
where $4L_0 b_0<r/8$. For $b_0<b<2b_0$ consider the closed
ball $\overline B(o,b)$. For $(c,y)$ inside it in the point
coordinate, label the point by the compact set
\[
        K(c,y)=\{z\in K:c(z)=c,\ D_s^c(x(z),y)\le r\}.
\]
Outside the ball the label is empty. Write $S$ for the set
where it is nonempty. The graph of the label is compact,
using the forward maps read on $K$, so $S$ is compact and
the compact-set labels are measurable. Indeed intersection
with an open set in the label space of centres is tested
by countably many compact tests. The set $S$ has positive
measure under the law of $(c,x)$.

Every witness in the label actually has distance less than
$r/8$ by \eqref{eq:short}. Hence two points over the same
$c$ in the ball at $D_s^c$-distance at most $r/2$ have
identical labels. Nonempty labels that intersect are equal.
Any two points with a common witness stay in the same small
charts of that witness forever.

For $1\le i\le s$, within a nonempty label separate points
according to finite $D_i^c$ distance. This is measurable here.
Indeed for a pair with a common witness and $D_i^c<\infty$,
their difference in the witness charts is
$O(e^{(-a_i+\eps_0)n})$. They therefore lie on a common
$W^i$ graph and their $D_i^c$ distance is at most one by
Lemma~\ref{l:solve}. Consequently the class inside this label
is obtained by imposing the closed condition $D_i^c\le1$.
Its graph is compact by projection with the common witness.
This gives compact-set labels $L_i(c,y)$, using the empty
set off $S$. Within each environment the layer $s$ records
exactly the nonempty classes of the first label, together
with its complement.

Choose the radius $b$ so that along almost every trajectory
the positions always avoid the boundary and
$|d(x_n,o)-b|>e^{-a_s n/2}$ eventually. This holds for
almost every radius by integration and Borel--Cantelli.

\subsection{The nested observations}

For $1\le i\le s$ let
\begin{equation}\label{eq:fixed}
 \B_i=\Zed\vee Q_{[0,\infty)}\vee
                 \sigma\big(L_i(c_j,x_j):j\ge0\big),
                 \qquad \B_0=\U .
\end{equation}
These are decreasing observations with
$\B_s\subset\cdots\subset\B_0$. Each $\B_i$-atom contains
a relative neighbourhood of the sampled point
because at fixed $\Zed$ a sufficiently small $D_i^c$ displacement
changes none of its point labels. Indeed the displacement at
time $j$ has $D_i^{c_j}$ size at most $e^{-a_i j}$ times its
initial size. Apply the boundary choice, the agreement of
nearby centre labels inside the ball,
$D_s^{c_j}\le D_i^{c_j}$, and property
\ref{it:neighbour} of $Q$. Conversely there is a first future
hit on $S$ almost surely. Agreement at that hit implies
$D_i^c<\infty$ by restoring finitely many steps.

For clarity, the plaque partitions may also be restricted to
arbitrarily small coordinate patches without changing any
sampled local dimensions. Within one $\B_i$-atom the point
set is separable for $D_i^c$. At the first hit it lies in a
small graph where the metric is equivalent to the ambient one,
and one has only finitely many earlier point coordinates to
adjoin, using the maximum of finitely many weighted distances.
Any further partition over the same data whose pieces contain
relative neighbourhoods at typical points thus makes only a
countable split there, up to null sets. Passing to a positive
conditional component of a countable mixture preserves the
sampled local dimensions by differentiation. Comparing two
constructions on their common refinement, or first restricting
each to countably many local graph patches, gives independence
of the choice. Here a partition along plaques is understood to
record point labels over $\Zed$, with relatively open
neighbourhoods at typical points and separable pieces in the
leaf metric. This convention specifies the conditional laws
also for a singular distribution on the leaf.

\begin{lemma}\label{l:fixed}
All the $\B_i$ generate backwards. For $1\le i\le s$,
\begin{equation}\label{eq:match}
        (\B_{i-1})_{-1}=(\B_i)_{-1}\vee\B_{i-1}.
\end{equation}
For each $i>0$, eventually almost surely the point diameter
given $(\B_i)_{-n}$ is at most $e^{-a_i n+o(n)}$.
Both local dimensions of the point given $\B_i$ are separately
almost surely constant.
\end{lemma}

\begin{proof}
Within a $\B_s$-atom the $\B_i$ relation for $i>0$ is
exactly $D_i^c<\infty$, by the first hit and the definition
at all hits. Finiteness is unchanged on removing one step,
so for $i>1$ the right side of \eqref{eq:match} recovers the
missing fine label at time $-1$. For $i=1$ it recovers the
point at time $-1$ by $Q_{-1}$. The opposite inclusions
follow from nesting and decrease.

In the interval from $-n$ to $0$ there is a hit at time
$-n+o(n)$ almost surely, by positive limiting frequency.
Conditioning on $(\B_i)_{-n}$ fixes the environment from
time $-n$ on, the hit time and the label there, of $D_i$
diameter at most one. This proves the asserted bound.
The increasing fields thus recover $x$ in the limit, and
by time translation also all its past values. They recover
the entire environment. For $\B_0$ this is immediate as well.

Finally, at the earlier observation $(\B_i)_{-1}$ the
conditional point law at time zero is the image of that
at time $-1$ by one known map. Local diffeomorphisms at
almost every sampled input preserve both sampled local
dimensions by partitioning into countably many bi-Lipschitz
patches and applying differentiation to their image measures.
By \eqref{eq:easy} adding information can only decrease the
dimensions. Thus at times $-1$ and $0$ the dimensions are
ordered and have the same distribution. They agree almost
surely, giving constancy by ergodicity.
\end{proof}

\section{Records with finite entropy}\label{s:record}

We return to charts at any sufficiently small accuracy
$\eps$. The observations \eqref{eq:fixed} are kept fixed.
Choose $\delta$ small enough for all the estimates of
Section~\ref{s:fast}, with the bound in
Proposition~\ref{p:Lip} less than $1/4$. We will take
$0<d_0'<d_*/10$ as small as needed. A chart expression of
one point relative to the chart of another always refers to
their point coordinates in $M$.

\begin{lemma}\label{l:adapt}
There is a partition $P$ with $\sH(P)<\infty$ refining $Q$
and the two-set partition by $S$ when $s>0$, with the
following properties on a set of full measure.
\begin{enumerate}
\item Two histories with the same forward environment and
$P$-observations at $j\ge0$ follow the forward charts of
the first history at distance at most $d_0'$ from the origins
at all those times.
\item Two histories with the same full environment and
$P$-observations at $j\le0$ follow its charts at this distance
for all $j\le0$.
\item For almost every history and all sufficiently large $k$,
any other history agreeing in the environment at $-k$ and the
$P$-observations at $-k\le j<k$ follows these charts at this
distance at least on $[-k,\lfloor k/2\rfloor]$.
\end{enumerate}
One can include any prescribed additional labels of finite
entropy.
\end{lemma}

\begin{proof}
Fix $L_0$ so that the set $E_0=\{\ell\le L_0\}$ has positive
measure. At every visit, let $b$ be the larger of the times to
the previous and to the next visit. Record the visit, $b$,
and the cell of $x$ in a grid of diameter at most
\[
              L_0^{-1}d_0' K^{-b},
\]
where $K>1$ exceeds all forward and inverse Lipschitz constants
of the globalized maps in the charts. These data are recorded
only at visits. By Kac's formula, $b$ integrated on $E_0$ is
finite. The same entropy estimate as for $Q$ applies.

From agreement at one visit, propagate forward or backward
in the charts over the corresponding gap, as far as the maps
and labels agree. The coordinate distance stays at most $d_0'$.
In the backward direction, the inverse in the chart produces
a genuine preimage in the injectivity ball. Property
\ref{it:branch} of $Q$ identifies it with the required past
point. To control an interval before the first future visit
use the backward estimate, and after the last past visit use
the forward one. For the last assertion there is a visit
in $(k/2,k)$ for all large $k$ by the ergodic theorem.
The record of the previous gap allows one to pull back to the
beginning of the window even if the previous visit is outside
it. This proves all the assertions.
\end{proof}

\subsection{A common set of equivalence relations}

Write
\[
 \Et_*=\Zed\vee\D,\qquad
 \Et_i=\B_i\vee\D\quad(0\le i\le s),
                  \qquad \D=P_{[0,\infty)}.
\]
Within an $\Et_*$-atom, two histories are in the same
$\Et_i$-atom for $i\ge1$ if and only if their points have
finite $D_i^c$ distance. In fact they have simultaneous
visits to $S$ and, in the first history's charts, finite
$D_i^c$ distance implies that the initial coordinates lie in
the same $W^i$ class. At each time the subsequent $D_i$
distance is at most $d_0'$ by Lemma~\ref{l:solve}. Taking
$d_0'<r/2$ for the fixed return set of Section~\ref{s:plaques},
their centre labels at every visit agree. The rest follows
from the definition of $L_i$. The converse follows from
agreement at a hit. In particular the following exponential
diameter bound holds on every such atom, up to null sets,
\begin{equation}\label{eq:pastdiam}
       \diam x\big((\Et_i)_{-n}(z)\big)
                    \le 2d_0'e^{(\lambda_i+2\eps)n}
                                   \quad(1\le i\le s).
\end{equation}
Here an observation with argument $z$ denotes its atom.
An $\Et_0$-atom fixes the point.

All points in one $\Et_*$-atom are on a common $W^j$ graph
in the chart of any member, where $j$ is the number of
distinct nonpositive exponents. Indeed their coordinates
remain bounded in forward time, and if $0<j<p$ one can
use a weight between one and the next expansion rate in
Lemma~\ref{l:solve}. If $j=0$ the bounded orbit over the
given forward maps in the common charts is unique, by
uniform expansion. If $j=p$ the graph is the whole space.
The same assertion with $j$ replaced by $i$ holds in each
$\Et_i$-atom for $1\le i\le s$. In particular
$\Et_*=\Et_s$ when there is no zero exponent.
When there is a zero exponent set $\Et_{s+1}=\Et_*$.
All consecutive pairs satisfy
\begin{equation}\label{eq:stepE}
       (\Et_{i-1})_{-1}=(\Et_i)_{-1}\vee\Et_{i-1}.
\end{equation}
For $i\le s$ this follows from \eqref{eq:match}. For the
extra layer use invariance of finite $D_s^c$ distance on
restoring a step, or $Q_{-1}$ when $s=0$.

The argument works in the charts of any representative of an
atom on the regular set. For instance if $x,y$ have finite
$D_i^c$ distance, then in a third member's charts their
difference decays at least at rate $e^{-a_i+\eps}$.
Conversely, membership in the same chart $W^i$ gives finite
$D_i^c$ distance by the sharp bound. This will allow choices
of coordinates common to a conditional law.

\section{Comparing transverse coordinates at returns}\label{s:return}

Fix a consecutive pair $\B=\Et_i,\A=\Et_{i-1}$ with
$\lambda_i\le0$. We construct a variable $Y$ for
Proposition~\ref{p:ball}. We will also use the construction
for the reverse dynamics on a past record. Only the common
charts, the relations inside them and \eqref{eq:stepE} will
be needed.

\subsection{Changing the centre of a chart}

Take $L_1$ with $\{\ell\le L_1\}$ of positive measure. We
can decrease $d_0'$ in Lemma~\ref{l:adapt} after fixing $L_1$.
Suppose two histories $a,b$ with $\ell\le L_1$ are in a
common $\B$-atom. For a history $z$ in this atom write
$H_b(z)$ for the coordinate of Section~\ref{s:fast} at
the point of $z$ in the chart of $b$. Define $H_a$ likewise.

\begin{lemma}\label{l:chartchange}
For sufficiently small $d_0'$ there is $K\ge1$, uniform for
these choices, such that on the atom
\[
          |H_a(z)-H_a(z')|\le K |H_b(z)-H_b(z')|.
\]
\end{lemma}

\begin{proof}
For $i=1$ the first block distance equals the whole coordinate
distance on $W^1$, so chart comparison suffices. Otherwise
write $x,y$ for the two vectors in the chart of $b$.
Take the point $w$ together with $x$ at the fast rate
$r=e^{\lambda_{i-1}+2\eps}$ and having $U$-coordinate $y^U$.
Then $w,y$ belong to the same $W^i$ graph and their
$U$-coordinates agree. Thus
\[
 \|w-y\|=|P_iw-P_i y|
       \le |H_b(z)-H_b(z')|+\tfrac14\|w-y\|.
\]
The full forward orbit of $w$ in the charts of $b$ is within
$2d_0' r^j$ of that of $x$ at time $j$, by
\eqref{eq:sharp}. It therefore represents a true orbit.
In the charts of $a$ this distance is bounded by
$2L_1 d_0'e^{\eps j}r^j$. Indeed the trajectory of $x$
is inside the $d_0'$ chart ball there. A point inside that
ball has distance at least $(1-d_0')/\ell(T^ja)$ from
the boundary of the chart image by the inverse Lipschitz
bound. Taking $d_0'$ small ensures that the extra orbit
stays inside the chart domain and has coordinates of norm
less than $d_*$. Since $r e^\eps<b_i:=e^{\lambda_i-\eps}$
with room for $\delta$, this is the same fast class there
by Lemma~\ref{l:solve}. It gives the same $H_a$ as $z$.
Lipschitzness of $H_a$ on the local $W^i$ graph,
the chart bounds and the estimate for $\|w-y\|$ prove
the result.
\end{proof}

\subsection{One metric per conditional law}

We may assume the history space is nonatomic. In the ergodic atomic
case it is a finite orbit, and the statements of
Theorems~\ref{t:main} and \ref{t:hypergen} follow directly.
Choose $E\subset\{\ell\le L_1\}$ of positive measure so small
that $\bP(E)\log K\le\eps$. Use a common $K$ over the
finitely many blocks. Include the indicator of $E$ in $P$.
The rare set is chosen after the chart comparison, so its
measure does not enter the constant $K$.

At a visit to $E$, choose a regular representative of
the $\B$-atom measurably and use its $H$-coordinate, denoted
$H_{\B}$ on that atom. Such a choice modulo null sets
can be made by realizing the conditional law from a uniform
variable and then fixing one parameter by Fubini. The
conditional law is supported on its atom and on the required
full-measure set, so the choice is valid for almost every
atom. At a general time put
\[
        n(z)=\min\{j\ge0:T^jz\in E\},\qquad
        Y(z)=H_{\B}(T^{n(z)}z).
\]
The next return and $\B$ at that time are determined by
$\B$ now. Within the current $\B$-atom, equality of $Y$
is equality of the $\A$-observations at the return and hence
at the current time, by \eqref{eq:stepE}. Thus
$\B\vee Y=\A$. Here and in the use of equality relations
to specify fields we use the standard Borel factorization
criterion that a measurable variable constant on the fibres of
another on a conull set is measurable with respect to it
modulo null sets. This follows by disintegration.
On a fixed $\B$-atom $Y$ is a Lipschitz function of the point,
by Proposition~\ref{p:Lip} and the fixed finite number of
maps to the return.

If $T^{-1}z\notin E$, the two times $-1,0$ use the same
return and no expansion occurs in \eqref{eq:pull}. If
$T^{-1}z\in E$, the return gap is $\tau=1+n(z)$.
Start with the chosen representative at time $-1$. Both
histories being compared agree there in $\B$, and hence
at every subsequent time. Along the chosen representative's
charts, apply \eqref{eq:stepLip} for $\tau$ steps. The
transported representative is in $E$ at the end because
the whole forward visit record agrees. Change to the chosen
representative there by Lemma~\ref{l:chartchange}. Thus
\eqref{eq:pull} holds for
\[
 L(z)=\ind_E(T^{-1}z)
          \big(\log K+(-\lambda_i+3\eps)(1+n(z))\big),
       \qquad \EE L\le-\lambda_i+4\eps ,
\]
where the expectation bound uses Kac's formula.
In particular Proposition~\ref{p:ball} gives
\begin{equation}\label{eq:one}
 J(\Et_i,\Et_{i-1})\le
 (-\lambda_i+4\eps)\mi_{Y_*\bP_z^{\Et_i}}(Y(z))
                 \le(-\lambda_i+4\eps)m_i .
\end{equation}
The middle term uses a variable on an ordinary Euclidean
space of dimension $m_i$. All estimates compare conditional
laws on the same coordinate, including for histories whose
past environments differ.

\section{Proof of the conditional formula}\label{s:conclusion}

By Lemma~\ref{l:fixed} and Lemma~\ref{l:transfer}, conditioning
on $\Et_i$ or on $\B_i$ gives the same two local dimensions
for the point, denoted by $\mi_i,\ma_i$, for $1\le i\le s$.
They are constants, independent of $P$ and of the accuracy of
the new charts. At $i=0$ both are zero. Also, by
\eqref{eq:nochange},
\[
           J_i:=J(\B_i,\B_{i-1})=J(\Et_i,\Et_{i-1})
                                    \qquad(1\le i\le s).
\]
These numbers are finite by \eqref{eq:one}. Apply
Proposition~\ref{p:bounds}, using \eqref{eq:pastdiam},
and the expectation estimate for $L$. We get
\begin{equation}\label{eq:trap}
 (-\lambda_i-2\eps)(\ma_i-\ma_{i-1})\le J_i
         \le(-\lambda_i+4\eps)(\mi_i-\mi_{i-1}).
\end{equation}
Let $\eps$ tend to zero. Starting at $i=1$, induction gives
$\ma_i=\mi_i=d_i(\Zed)$ and
\begin{equation}\label{eq:layer}
             J_i=|\lambda_i|\,\gamma_i(\Zed),
               \qquad 0\le\gamma_i(\Zed)\le m_i .
\end{equation}
This is the single-layer likelihood formula. It describes
the gain from knowing the present finer plaque when inferring
the previous coarser plaque.

For $\Zed\subset\Zed'$ take exactly the same auxiliary labels
and transversal $Y$ built for $\Zed$. In the finer system
$\Et_i'=\Et_i\vee\Zed'$ and the same $Y$ distinguishes the
finer subplaques and obeys the same geometric inequalities.
Indeed these inequalities hold for all regular pairs in a
common previous atom on a conull set, and remain valid after
restriction. By \eqref{eq:easy} its conditional lower dimension
can only decrease. Thus, for $i\le s$,
\[
 J_i'\le(-\lambda_i+4\eps)
                 \mathop{\rm ess\,inf}_{z}\mi_{Y_*\bP_z^{\Et_i}}(Y(z))
                 \le(-\lambda_i+4\eps)\gamma_i(\Zed).
\]
For the last inequality, the proof of
Proposition~\ref{p:bounds}(i) bounds any almost sure constant
lower bound for this transverse dimension by $\gamma_i(\Zed)$.
Letting $\eps\downarrow0$ gives \eqref{eq:order}.

Now sum the $J$'s from $\Et_*$ to $\Et_0$. Lemma~\ref{l:chain}
applies, and Proposition~\ref{p:future} for $\Zed\subset\U$
gives
\begin{equation}\label{eq:total}
 \hf(\Zed)+h(T,P\mid\G)
    =\fold(\Zed)+\sum_{i=1}^s J_i+J_{\rm c},
        \qquad 0\le J_{\rm c}\le4\eps\dim M .
\end{equation}
Here $J_{\rm c}$ vanishes in the absence of zero exponents.
Otherwise it is the last comparison \eqref{eq:one} with
$\lambda_i=0$. Condition \eqref{eq:branch} follows from
$Q$ and $\U$ generates backwards by the natural extension.
For each $\eps$ this identity allows arbitrary additional
finite labels in $P$. Hence $\hf(\Zed)$ and $\hc$ are finite,
and taking a supremum over those labels and then sending
$\eps$ to zero proves \eqref{eq:general}. Taking the invariant
observation $\G$ gives $\hf(\G)=0$.

Finally, if all exponents are negative, the $\B_s$ pieces
contain ordinary neighbourhoods along the point coordinate
at fixed $\Zed$. Their conditional point laws thus have the
same local dimensions as the law given $\Zed$ alone, by
countable splitting and differentiation. The latter law for
$\G$ is purely atomic. Indeed, take two conditionally independent
histories given $\G$. Their joint law is stationary by
invariance of $\G$, and their points use the same forward
maps. On the event that their points tend together in the
future the two points already agree at time zero, by
recurrence. But almost every first point has an attracting
neighbourhood by the chart estimates. The second point
has positive conditional probability to be there. Thus
almost every sampled point is an atom. The same argument
at each time gives $x_{-1}$ determined by $\G,x$, since
on a common $\G$-fibre the point law maps onto the next
one and two distinct atoms cannot merge. Therefore
$\fold(\G)=0$, and \eqref{eq:general} for $\G$ gives
$\hc=0$. This completes the proof of Theorem~\ref{t:main}.

\tocgroup{IV. Joining expanding and contracting directions}
\section{Two windows of arbitrary driving data}\label{s:windows}

For the hyperbolic assertion we need to join two conditional
dimensions. We isolate the probabilistic argument. Let $P$
have finite entropy and let $\Zed$ be any decreasing observation.
As before, $\G=\bigvee_n\Zed_{-n}$.
In this part write
\begin{align}
  \A&=\Zed\vee P_{[0,\infty)},&
  \B&=\G\vee P_{(-\infty,0]},\nonumber\\
  W_k&=\Zed_{-k}\vee P_{[-k,0)},&
  V_k&=P_{[0,k)} .\label{eq:WV}
\end{align}
The first two fields will describe stable and unstable pieces.
The past record $W_k$ includes the forward environment starting
at time $-k$ and may be nonatomic. The symbol $p(Y\mid\F)$
denotes the probability of the \emph{sampled} value of a
countable observation $Y$ given $\F$.
For any conditional comparison of the true law with a
probability predictor based on the conditioning data,
the probability of a sampled likelihood ratio below
$e^{-t}$ is at most $e^{-t}$. We use the same fact for
densities. In particular
\begin{equation}\label{eq:predict}
 p(Y_k\mid\F_k)\ge e^{-o(k)}p(Y_k\mid\F'_k)
               \quad\text{a.s. if }\F'_k\subset\F_k
\end{equation}
by Borel--Cantelli. This notation means a lower log rate of
at least zero for the ratio. The variables may change with $k$.

\begin{lemma}\label{l:windows}
Almost surely, with the density evaluated at the sample,
\begin{equation}\label{eq:windowbounds}
 \frac{p(V_k\mid\B)}{p(V_k\mid W_k)}\le e^{o(k)},\qquad
 \frac{d(W_k)_*\bP_z^\A}{d(W_k)_*\bP_z^{\Zed}}(W_k(z))
                          \le e^{o(k)} .
\end{equation}
\end{lemma}

\begin{proof}
Put $h=h(T,P\mid\G)$. First,
$-\log p(V_k\mid\B)=kh+o(k)$ by expanding the product of
successive probabilities given $\G$ and the entire earlier
$P$ record, and applying the ergodic theorem. The label at
time zero is already known. The reverse statement gives
\[
           -\log p(P_{[-k,0)}\mid\G,P_{[0,\infty)})
                      =kh+o(k).
\]

For either starting time $a=0,-k$, we claim
\begin{equation}\label{eq:prediction}
 -\log p(P_{[a,a+k)}\mid\Zed_a)\le kh+o(k).
\end{equation}
For a fixed $m$, predict the first $m$ symbols by their
unconditional one-symbol laws. At position $j\ge a+m$
use the conditional law given $\Zed_{j-m},P_{[j-m,j)}$.
This is an available predictor since $\Zed_{j-m}\subset\Zed_a$.
Its log loss per step tends to
$\sH(P_0\mid\Zed_{-m},P_{[-m,0)})$ by the forward or backward
ergodic theorem. The first $m$ costs divided by $k$ tend to
zero even for $a=-k$ by integrability and Borel--Cantelli.
The true law performs at least as well to within $o(k)$ by
the likelihood comparison above, applied to the joint predictor.
Let $m\to\infty$ to obtain \eqref{eq:prediction}.

Taking $a=0$ and using \eqref{eq:predict} for
$\Zed\subset W_k$ proves the first bound in
\eqref{eq:windowbounds}. For the other one, reveal
$\Zed_{-k}$ first. The corresponding log density is $o(k)$
by Proposition~\ref{p:forget}, which did not require backward
generation. The remaining factor is
\[
 \frac{p(P_{[-k,0)}\mid\Zed_{-k},P_{[0,\infty)})}
      {p(P_{[-k,0)}\mid\Zed_{-k})}.
\]
The numerator is at most $\exp(-kh+o(k))$ by the reverse
statement and \eqref{eq:predict} with the larger field
$\G\vee P_{[0,\infty)}$. Apply \eqref{eq:prediction} to
the denominator. The factorization is justified by
disintegrating first over $\Zed_{-k}$ and then over the
countable name. For the latter, conditional on almost every
$\Zed_{-k}$, further conditioning cannot charge a symbol
of conditional probability zero except on a null set.
\end{proof}

\subsection{Reading a cell from the two windows}

Take countable observations $Q_n$ and put $k=\lceil Cn\rceil$
for some fixed $C>0$. In what follows $V=V_k,W=W_k$.

\begin{proposition}\label{p:upper}
Suppose
\begin{equation}\label{eq:decoded}
                 p(Q_n\mid W,V)\ge e^{-o(n)}
                                \quad\text{a.s.}
\end{equation}
Then almost surely
\begin{equation}\label{eq:join}
  p(Q_n\mid\Zed)\ge e^{-o(n)}
                         p(Q_n\mid\A)\,p(Q_n\mid\B).
\end{equation}
\end{proposition}

\begin{proof}
Fix $\eps>0$ and put $t=e^{\eps n}$. In this proof $q$ denotes
a possible cell and $p(q\mid\F)=\bP(Q_n=q\mid\F)$.
First, almost surely eventually
\begin{equation}\label{eq:half}
                  p(Q_n\mid\B)\le t^3p(Q_n\mid W).
\end{equation}
Indeed consider samples with $p(V\mid\B)\le t p(V\mid W)$
and $p(Q_n\mid W,V)\ge1/t$. Given $\B$, these samples with
$Q_n=q$ have probability at most
\[
             \sum_{v:\ p(q\mid W,v)\ge1/t}
                       t p(v\mid W)\le t^2 p(q\mid W).
\]
Here $W$ is known from $\B$. Sum over $q$ violating
\eqref{eq:half} to obtain a bound $1/t$. The two screening
conditions hold eventually by the lemma and
\eqref{eq:decoded}, so Borel--Cantelli proves
\eqref{eq:half}.

Next restrict to samples where the second density in
\eqref{eq:windowbounds} is at most $t$. Given $\A$, the
probability of such samples with $Q_n=q$ and
\[
                  p(q\mid W)p(q\mid\A)>t^2p(q\mid\Zed)
\]
is at most $p(q\mid\A)/t$. Indeed discard the cell condition
and integrate over the indicated values of $W$ under the
law given $\Zed$, with factor $t$. Use Markov's inequality
and $\EE[p(q\mid W)\mid\Zed]=p(q\mid\Zed)$ with the threshold
fixed by the chosen $\A$-data. Null cells can be discarded.
Sum over $q$ and use Borel--Cantelli again. Together with
\eqref{eq:half} this proves \eqref{eq:join} on letting
$\eps\downarrow0$.
\end{proof}

\section{Intersections of two records}\label{s:crossing}

Take a point $x$ in a compact Riemannian manifold and use
dyadic cells $Q_n=Q_n(x)$ of mesh $2^{-n}$ as in
Section~\ref{s:neighbour}. Suppose, given $\A$ and $\B$
respectively, its laws are exact dimensional with constant
dimensions $d_A,d_B$. If \eqref{eq:decoded} holds,
Proposition~\ref{p:upper} bounds the upper local dimension
given $\Zed$ by $d_A+d_B$. Here is a complementary lower
bound that uses no independence in the original process.

\begin{proposition}\label{p:lower}
Suppose almost all histories are covered by countably many
measurable sets $\Gamma$ with the following property.
On each such set, for any $\A$-value $a$ and $\B$-value $b$
over the same $\Zed$-value, the number of cells meeting
both point sets
\[
    x(\Gamma\cap\{\A=a\}),\qquad x(\Gamma\cap\{\B=b\})
\]
is at most $e^{o(n)}$, uniformly over these values. Then the
lower local dimension given $\Zed$ is at least $d_A+d_B$
almost surely.
\end{proposition}

\begin{proof}
Fix $\eps>0$. By further restricting to countably many
sets, impose for all $n\ge N$ on $\Gamma$
\[
      p(Q_n\mid\A)\le2^{-n(d_A-\eps)},\qquad
      p(Q_n\mid\B)\le2^{-n(d_B-\eps)}.
\]
For fixed $\Zed$-data denote the two conditional marginal laws
of the records by $\alpha,\vartheta$. Let $S_q$ consist of
the $\A$-values where the conditional probability of
$\Gamma\cap\{Q_n=q\}$ is positive, and use $T_q$ for the
corresponding $\B$-values. We can use versions supported on
the observed fibres, ignoring a single null set in each
marginal. With $m_q=\bP(\Gamma,Q_n=q\mid\Zed)$, we have
\[
 m_q\le2^{-n(d_A-\eps)}\alpha(S_q),\qquad
 m_q\le2^{-n(d_B-\eps)}\vartheta(T_q).
\]
The multiplicity bound applies to the rectangles
$S_q\times T_q$ under $\alpha\otimes\vartheta$. It matters
here that the bound holds even for pairs that cannot be
realized together. Multiplication and integration give
\[
          \sum_q m_q^2\le
                       2^{-n(d_A+d_B-2\eps)+o(n)}.
\]
Thus the restricted mass of cells with
$m_q>2^{-n(d_A+d_B-3\eps)}$ is summable in $n$.
Borel--Cantelli gives the desired exponent up to $3\eps$
for the restricted measure. For almost every sampled history
in $\Gamma$, the ratio of the restricted to the full cell
mass tends to a positive number, by martingale convergence
to $\bP(\Gamma\mid\Zed,x)$. Now use the countable covering,
\eqref{eq:gridpoint} and then $\eps\downarrow0$.
\end{proof}

\begin{lemma}\label{l:cones}
A sufficient condition for the multiplicity bound is the
following. In a bi-Lipschitz chart on the point set of
$\Gamma$ with fixed coordinates $(u,v)$,
\[
 \begin{array}{ll}
       2|\Delta v|\le|\Delta u| &\text{for equal }\A
                 \text{ observations},\\
       2|\Delta u|\le|\Delta v| &\text{for equal }\B
                 \text{ observations}.
 \end{array}
\]
Here $\Delta$ denotes the difference between any two points
arising from histories in $\Gamma$. One group of coordinates
may be absent.
\end{lemma}

\begin{proof}
For two cells counted for the same pair of records choose
points $x,y$ in those cells realizing the first record and
$z,w$ in the same respective cells realizing the second.
With the maximum norm, the discrepancies between $x,z$
and between $y,w$ are at most $r=C2^{-n}$. Hence
\[
       |x_u-y_u|\le2r+\tfrac12|z_v-w_v|
                      \le3r+\tfrac14|x_u-y_u|.
\]
Thus $|x-y|\le4r$. In the original embedding all cells counted
are within a fixed multiple of their mesh of one of them.
Only boundedly many are possible.
\end{proof}

This proof of the lower bound does not require a Lipschitz
map taking one full unstable disk onto another along stable
leaves. Only the directions of chords in two families of
small disks enter the count.

\section{The unstable conditionals}\label{s:back}

Assume from now on that no exponent is zero.
Apply Lemma~\ref{l:adapt} and write $P^0$ for one such fixed
partition. Decrease the perturbation size first so that the
inverse chart maps also satisfy the smallness assumptions of
Section~\ref{s:fast} with the blocks in reverse order.
Indeed the inverse derivative differs from the inverse block
map by $O(\delta)$ and has H\"older seminorm $O(\delta)$
by the inverse matrix identity. The corresponding constants
are uniform since all block rates are fixed.
In particular the backward charts follow any pair of actual
histories in a common past record, even in the folding case.
We use only the identity between the two adjacent coordinates
in the forward chart, solved backwards.

We show that the point law given
\[
                    \B^u=\G\vee P^0_{(-\infty,0]}
\]
has constant exact dimension $d^u(\G)$, and prove the assertion
about the positive exponents in Theorem~\ref{t:hypergen}.
For diffeomorphisms this also follows from the preceding
stable result with time reversed and the full invariant
environment, using Lemma~\ref{l:transfer}. We give the
argument that works with folds.

\subsection{A flag on histories}

Use dynamics $T^{-1}$ in this subsection. The decreasing
observation $\B^u$ generates backwards for these dynamics,
that is, $\bigvee_{n\ge0}(\B^u)_n$ is everything.
Indeed agreement in all the labels and the full environment
forces agreement of the points by boundedness of their
chart differences in both directions. The bounded forward
and bounded backward classes through zero are graphs over
complementary blocks with small slopes, so intersect only
at zero. More explicitly, in Lemma~\ref{l:solve} the slow
component of the simultaneous difference of two orbits on
one graph is at most
$\delta\|\Delta U\|/(b-r)$ initially, by taking the
weighted supremum of the last equation in \eqref{eq:update}.
One can choose $r$ strictly between the stable and unstable
rates, for example $r=1$. Use this bound also backwards.
The point at every time is determined, proving the claim.
Thus $P^0$ is a two-sided generator relative to $\G$.

Write $\kappa_1<\cdots<\kappa_u<0$ for the negative exponents
in reverse time, so $-\kappa_j=\lambda_{p+1-j}$. Choose cuts
as in \eqref{eq:cuts} for this list. Within a $\B^u$-atom take
the successive equivalence relations given by
\begin{equation}\label{eq:back}
    \sup_{n\ge0} e^{a_j^u n}d(x_{-n},x'_{-n})<\infty .
\end{equation}
The last is the whole atom, by the common past charts and
hyperbolicity. The finest relation, indexed by zero, is
equality of the point. It is equality of histories, since
$\G,x$ determine the future and the past $Q$ labels then
recover every past point.

These relations are measurable partitions. To see this,
start in each $\B^u$-atom and select a regular chart
representative as in Section~\ref{s:return}. In those charts
the points are all on the backward $W^u(0)$ graph, using
$u$ here as the number of reverse negative blocks.
Within this graph the equivalence relation for the preceding
cut is exactly equality of the last transverse coordinate
of Section~\ref{s:fast}. Indeed differences satisfying
\eqref{eq:back} are read in these charts with an extra factor
at most $\ell e^{\eps n}$, and the converse uses the chart
contraction rates. Adjoin that coordinate and repeat on
the resulting atoms.
Denote the nested observations by
$\B^u_u=\B^u\subset\cdots\subset\B^u_0$.
If $u=0$, the common past charts already fix the point.
The matching identities in reverse time are
\[
           (\B^u_{j-1})_1=(\B^u_j)_1\vee\B^u_{j-1}.
\]
For positive cuts this follows since a finite initial step
does not affect \eqref{eq:back}. At index zero the previous
point for the reversed system is $x_1=f_cx$, a known function
of the present data. The fields are decreasing for $T^{-1}$ since
a shift into the past retains less of the past record and
preserves the equivalence relations.

\subsection{Changing accuracy in the past}

All these fields generate in the direction just proved and,
for $j\ge1$, the diameter of $x$ given $(\B^u_j)_n$ is at
most $2d_0'e^{(\kappa_j+2\eps_0')n}$ for the original chart
accuracy $\eps_0'$. Their lower and upper local dimensions are
constant, as in Lemma~\ref{l:fixed}. In this direction the map
from $x_1$ to $x$ on an atom at time one is the specified
inverse branch, locally bi-Lipschitz at regular points.
More directly the common charts on that atom give a single
bi-Lipschitz comparison between those two sets of point
coordinates.

Refine $P^0$ by the labels of Lemma~\ref{l:adapt} for any
smaller accuracy, including a rare return indicator as in
Section~\ref{s:return}. Add their past record to all the
$\B^u_j$. The local dimensions and the single-layer
informations are unchanged by Lemma~\ref{l:transfer} and
\eqref{eq:nochange}, applied to $T^{-1}$. On each refined
atom the relations \eqref{eq:back} are read in the new charts
just as before. The argument of Section~\ref{s:return} thus
applies. In its change of centre, the auxiliary orbit constructed
in one backward chart sequence satisfies the forward equations
between successive points. When it remains in the domains of
the other charts the same equations give the required inverse
transition there. There is no assertion of a global inverse.
Likewise, transport to the next return is Lipschitz on
the atom by the finite string of common inverse chart maps.

We obtain \eqref{eq:trap} with the $\kappa_j$ and therefore
exact dimensions, with increments $\gamma^u_j$ satisfying
\[
      |\kappa_j|\gamma^u_j
         =\sI((\B^u_j)_1;\B^u_{j-1}\mid\B^u_j).
\]
Independence of the initial choice of adapted record follows
by using a common refinement of two records and the same cuts.
For different choices of cuts one first refines using
charts with accuracy valid for both. At the last layer write
$d^u(\G)=\sum_j\gamma^u_j$. By Lemma~\ref{l:chain} the sum
of the displayed informations is
\[
  \sH(P^0_1\mid\G,P^0_{(-\infty,0]})
       =h(T,P^0\mid\G)=\hc ,
\]
since $\B^u_0$ is the full observation. This also handles
an empty flag, in which case $\B^u$ is already full.

\section{Proof of the hyperbolic formula}\label{s:joinproof}

Use the notation of \eqref{eq:WV} with $P=P^0$, taking the
charts sufficiently accurate for both time directions.
In the absence of a zero exponent, Section~\ref{s:record}
gives $\A=\Et_s$. By Sections~\ref{s:conclusion}
and \ref{s:back} the two laws given $\A$ and $\B$ have
dimensions $d_s(\Zed)$ and $d^u(\G)$ respectively.

\subsection{A finite name determines a small cell up to bounded ambiguity}

Fix $k=\lceil Cn\rceil$. The joint observation of $W_k,V_k$
fixes the maps from time $-k$ on and the labels in
$[-k,k)$. At a typical history and for all large $k$, any
other regular history with these data has a coordinate orbit
of norm at most $d_0'$ throughout
$[-k,\lfloor k/2\rfloor]$ by Lemma~\ref{l:adapt}.
The initial difference at time zero is then at most
$C_1 e^{-c_1 k}$ for some fixed $c_1>0$.
Indeed, if the unstable component dominates at time zero,
it continues to dominate and expands forwards by a fixed
factor greater than one. Otherwise the stable component
dominates and expands backwards by such a factor. This is
immediate from the block estimates of Lemma~\ref{l:charts}
and their inverse versions, by taking the perturbation
smaller than the margins at one. With either block absent
only one argument is needed.

Choose $C$ so large that $C_1e^{-c_1 k}<2^{-n}$ eventually.
Thus given the two windows there are only boundedly many
possible level-$n$ cells, eventually along almost every
sample. More formally the conditional point law is supported
within this distance of the sampled point whenever the stated
chart bound holds, on a set of full measure. On the data
where at most $N$ cells have positive probability the chance
of sampling one with conditional mass below $e^{-\eps n}$
is at most $Ne^{-\eps n}$. This proves \eqref{eq:decoded}
and hence the upper dimension bound by
Proposition~\ref{p:upper}.

\subsection{Chord directions}

The images of one $\A$-atom in a member's time-zero
chart lie on the graph through zero over the stable blocks.
Similarly for $\B$ over the unstable blocks. In either case
the graph slopes are at most $1/8$ by the estimate in
Section~\ref{s:back}, shrinking $\delta$ if necessary.
These statements use the chart of the first member of each
pair and hold simultaneously on a fixed conull set.

We explain why fixed cones as in Lemma~\ref{l:cones} suffice
on countably many sets, even though the charts used for
different pairs need not agree. In a smooth local coordinate
patch group the invertible matrices $D\Phi_z(0)$, expressed
in those coordinates, into countably many sets with
$\|D^{-1}D\Phi_z(0)-I\|<1/32$ for a fixed invertible $D$
in each group. Shrink to countably many sets where for
sufficiently nearby second points the linearization error
of $D^{-1}\Phi_z$ at zero is at most $1/32$ times the
norm of the displacement in chart coordinates. This is
possible by differentiability, the inverse chart bounds
and measurability, grouping by a positive lower bound on
the admissible distance and then subdividing into smaller
patches. In the resulting fixed coordinates the chord
therefore differs from its chart vector by at most $1/16$
times the norm of that vector. The graph slope bound
implies the two cone inequalities, using maximum norms
on each group of blocks. These coordinates are bi-Lipschitz
on the small patches.
Lemmas~\ref{l:cones} and Proposition~\ref{p:lower} now
give the lower dimension bound.

This completes Theorem~\ref{t:hypergen} and thus also
Theorem~\ref{t:iid}. In particular with $m_z^\F$ the law
of $x$ given $\F$, we have for almost every history
\begin{equation}\label{eq:almost}
        m_z^{\Zed}(B(x,r))=
        m_z^\A(B(x,r))\,m_z^\B(B(x,r))\,r^{o(1)}
                                    \qquad (r\downarrow0).
\end{equation}
The equality is at the level of logarithmic rates. It does
not assert bounded density ratios or independence.

\tocgroup{V. Consequences}
\section{Flags and ordered splittings}\label{s:flags}

We prove Corollary~\ref{c:flags}. Write
$\chi_1>\cdots>\chi_N$ for the distinct matrix exponents
and $E_a$ for the corresponding Oseledets spaces, of
dimensions $e_a$. Denote by $U_i=E_1+\cdots+E_i$ the
increasing flag at the top of the spectrum. This flag is
measurable in the strict past of the matrices since it is the
filtration for backward products of the inverses. Hence
its law is stationary and its stationary trajectory is
ergodic as a factor of the iid process. This also holds
for any selection of its steps.

Fix a set of cuts $I\subset\{1,\ldots,N-1\}$. The tangent
exponents for the corresponding partial flag are
\begin{equation}\label{eq:roots}
       \chi_b-\chi_a,\quad a<b,\quad I\cap[a,b)\ne\varnothing,
                 \qquad\text{with multiplicity }e_a e_b .
\end{equation}
Each pair is counted once, even when several cuts separate
it. To see the formula, the tangent space is the quotient
of endomorphisms of $\R^d$ by those preserving the selected
flag, as follows by differentiating the orbit map. In the
Oseledets splitting a complement is the direct sum of
$\Hom(E_a,E_b)$ over the indicated pairs. Transport acts
on a block by composition with the matrix on $E_b$ on
the left and its inverse on $E_a$ on the right. The
extreme singular value estimates on each Oseledets space
give the displayed difference. The comparison with a
Riemannian norm costs only tempered factors. Indeed the
projections onto the Oseledets spaces along the other
summands are tempered, by the multiplicative ergodic
theorem, and extracting the blocks of any representative
uses two such projections. The norm on the quotient formed
using the Euclidean metric is uniformly equivalent to a
smooth tangent norm by compactness.

The smooth moment \eqref{eq:mom} holds for these actions.
In the exterior projective embeddings of the Grassmannians
each component uses a projective map induced by a wedge
power of the matrix. On the unit sphere the map for a
linear operator $A$ is $v\mapsto Av/|Av|$. Its first two
derivatives are bounded by a polynomial in
$1+\|A\|+\|A^{-1}\|$ by differentiation, using
$|Av|\ge1/\|A^{-1}\|$. The same applies to the inverse.
Products and restriction to the fixed compact embedded flag
manifold preserve bounds of this kind. The first log moment
of the matrices therefore suffices.

All the rates in \eqref{eq:roots} are negative. Group equal
gaps and order the resulting positive numbers $b_1>\cdots>b_l$.
For the law of this partial flag we have the formula
\begin{equation}\label{eq:flags}
    \dim\Law((U_i)_{i\in I})=
           \sum_{j=1}^l\frac{J_j}{b_j},
           \qquad \sum_j J_j=\hf ,
\end{equation}
where $J_j$ is the previous-plaque information
\eqref{eq:layer} with the forward map sequence given.
In particular $0\le J_j\le b_j$ times the total multiplicity
of that gap. The one-exponent case has empty sums.

Apply the proof to the inverse walk to obtain the increasing
flag in the other order, equivalently the spaces
$V_i=E_i+\cdots+E_N$. The two flags use disjoint halves
of the iid sequence and are independent. The map from a
splitting to its two flags is a smooth bijection onto the
open set of opposite flags, with smooth inverse given by
$E_i=U_i\cap V_i$. On this open set the dimensions of the
intersections are fixed, so smoothness follows also by
elimination in a locally nonsingular minor. The two flag
laws give full product measure to this set. Dimensions add
for the product by comparison with products of balls and
are preserved by the local diffeomorphism. This proves the
corollary.

\section{Affine systems and the marginal law}\label{s:affine}

\begin{corollary}\label{c:affine}
Let $(A,b)$ have any probability law on
$\GL(d,\R)\times\R^d$ with
\[
           \EE\log(2+\|A\|+\|A^{-1}\|+|b|)<\infty .
\]
If the iid linear products have no zero exponent, every
ergodic stationary probability for the iid affine maps
$x\mapsto Ax+b$ is exact dimensional. If the top exponent
is negative the stationary probability exists, is unique
and its dimension is $\sum_i J_i/|\lambda_i|$, with
$\sum_i J_i=\hf$.
\end{corollary}

\begin{proof}
Use the projective action of
$\left(\begin{smallmatrix} A&b\\0&1\end{smallmatrix}\right)$
and the invariant affine chart. The derivative moments follow
as in Section~\ref{s:flags}. The change from Euclidean
coordinates to projective ones has both derivative bounds
controlled by a polynomial in $2+|x|$. Indeed one can use
$(x,1)/\sqrt{1+|x|^2}$ and divide by the last coordinate
for the inverse. Along a stationary path $\log(2+|x|)$
has integrable increments in absolute value, by the affine
map and its inverse. Thus $2+|x_n|$ is tempered by the
coboundary argument in Lemma~\ref{l:charts}. The tangent
exponents remain the exponents of $A$. Theorem~\ref{t:iid}
applies and the local metric change does not affect dimension.

For negative top exponent the series with terms
$b_{-1}, A_{-1}b_{-2}, A_{-1}A_{-2}b_{-3},\ldots$
converges almost surely by the exponential decay of the
backward-indexed products and the subexponential growth of
the translations. It gives a stationary solution measurable
in the past and hence ergodic. Coupling any two initial laws
to the same independent future maps makes their distance
tend to zero almost surely, proving uniqueness.
\end{proof}

In this setting the information $J_i$ can be read without
local plaques. Given the forward linear sequence, let $V_i$
be the subspace of vectors contracting with rates at most
$\lambda_i$ and put $V_0=0$. The full affine stable leaves
are $x+V_i$. For negative top exponent write $Y_i=x+V_i$,
as a point of the quotient (or using orthogonal representatives).
Then
\begin{equation}\label{eq:affineinfo}
              J_i=\sI((A_{-1},b_{-1});Y_{i-1}\mid\C,Y_i).
\end{equation}
Here $\C$ records all the maps from time zero on.
Indeed put $\F_i=\C\vee Y_i$. We have
$(\F_i)_{-1}=\F_i\vee(A_{-1},b_{-1})$ by equivariance of
the subspaces and invertibility on the quotients. The
$\F_i$ generate backwards since $x$ is a function of the
full map history. In each quotient fibre the local plaques
of \eqref{eq:fixed} partition it into countably many pieces
on the regular set. To identify the information exactly we
give a comparison below.

\subsection{Comparing local and global observations}

\begin{lemma}\label{l:pieces}
Let $\F\subset\B\subset\U$ be decreasing observations,
with both pairs $\F\subset\U$, $\B\subset\U$ satisfying
\eqref{eq:compatible} and having finite $J$. Suppose the
law of $\B$ given $\F$ is purely atomic almost surely.
Then $J(\B,\U)=J(\F,\U)$.
\end{lemma}

\begin{proof}
Write $p$ for the mass of the observed atom of $\B$ given
$\F$. This is positive almost surely. Write $L_\B(n)$
for the density in \eqref{eq:pointRN} with $\A=\U$,
and similarly for $\F$. We claim
\[
                  L_\B(n)=L_\F(n)\,p/p_{-n}
                      \qquad\text{almost surely}.
\]
Indeed, sample $\B_{-n}$ in two steps, first $\F_{-n}$,
then the countable choice within it. Relative to sampling
given $\F$, sampling given $\U$ gives the first coordinate
density $L_\F(n)$, then makes the second coordinate
deterministic since $\U_{-n}=\F_{-n}\vee\U$. The additional
density factor on the realized choice is $1/p_{-n}$.
On the other hand, sampling given $\B$ simply restricts the
law given $\F$ to the observed present atom of mass $p$,
since $\B_{-n}$ determines $\B$. This proves the claim.
Stationarity gives $(\log p-\log p_{-n})/n\to0$ in
probability, even without an entropy bound on the countable
choice. The two log densities divided by $n$ have constant
almost sure limits by Lemma~\ref{l:chain}.
\end{proof}

For the affine system, on the regular set, agreement on $Y_i$
is precisely finite $D_i^c$ distance over the same future maps.
Indeed differences evolve by the linear products and the metric
correction on the two trajectories is tempered. Within a coset
the $D_i^c$ metric is bounded by a constant times Euclidean
distance, by the operator bound on $V_i$ and the bounded forward
derivative of the affine inclusion into projective space. Thus
$\F_i\subset\B_i$ and the split is countable by the relative
neighbourhood property in Section~\ref{s:plaques}.
Both required compatibilities with $\U$ follow from
invertibility and the inclusion of $\C$ in these fields.
Finiteness for $\F_i$ follows by Lemma~\ref{l:chain} with
$\C\subset\F_i\subset\U$, and for $\B_i$ by \eqref{eq:layer}.
Apply Lemma~\ref{l:pieces} and subtract the corresponding
equality at $i-1$, using Lemma~\ref{l:chain} and
$(\F_i)_{-1}=\F_i\vee(A_{-1},b_{-1})$. This proves
\eqref{eq:affineinfo}.

\subsection{An explicit observation for a flag}\label{s:explicit}

There is a corresponding coordinate formula for every
partial flag of Section~\ref{s:flags}. Here take the driving
variables to be the matrices themselves, and $\C$ to be
their future starting at time zero. Group the indices into
consecutive intervals separated by the cuts $I$. Choose
a splitting adapted to the descending filtration
$V_a=E_a+\cdots+E_N$, which is read from $\C$.
For instance use $V_a\ominus V_{a+1}$, with $V_{N+1}=0$.
In this splitting the sampled partial flag has a unique
representative $1+X$ acting on the standard increasing
partial flag, with $X$ strictly lower triangular in the
\emph{grouped} blocks. Indeed each selected space is
transverse to the complementary descending space. For each
group, take the unique lifts of its coordinate vectors into
the corresponding selected space with zero entries in earlier
groups. Use the whole space at the last step.

For $1\le j\le l$ let $Y_j$ consist of the fine blocks
$X_{ba}$ from \eqref{eq:roots} satisfying
\[
                         \chi_a-\chi_b<b_j.
\]
Let $Y_0$ record all blocks. Thus the first observation
removed is that of the largest gaps, and $Y_l$ is empty.
Then in \eqref{eq:flags}
\begin{equation}\label{eq:flaginfo}
               J_j=\sI(g_{-1};Y_{j-1}\mid\C,Y_j).
\end{equation}

To prove this, a change of adapted coordinates is given by
a matrix $h$ lower triangular in the fine blocks, with
invertible diagonal blocks. If $D$ is its grouped block
diagonal part, the new representative is
$h(1+X)D^{-1}$. For two representatives the difference
becomes
\[
                         h(X-X')D^{-1}.
\]
A difference in position $(b,a)$ contributes only to
positions $(b',a')$ with $b'\ge b$, $a'\le a$, hence
with gap at least $\chi_a-\chi_b$. Applying this to the
inverse coordinate change as well shows that each
truncation transforms by an invertible affine map.
The same calculation applies to transport between the
adapted coordinates at two successive times. Consequently
$\F_j=\C\vee Y_j$ satisfies
$(\F_j)_{-1}=\F_j\vee g_{-1}$.

For the metric comparison alone use the actual Oseledets
splitting along the sampled history. The sampled representative
is now the identity. Under $n$ steps each other block in
the chart evolves by the linear action used to prove
\eqref{eq:roots}. Thus every fixed nonzero block decays at
exactly its gap rate. The distortion in comparing these
coordinates to flag distance is tempered near the identity.
Indeed the direct sum of orthonormal bases of the $E_a$ has
bounded norm and tempered inverse. Its action and inverse
on flags have polynomial Lipschitz bounds as in
Section~\ref{s:flags}, and the fixed standard chart is
bi-Lipschitz on a small closed ball. Every fixed chart vector
eventually enters this ball in the moving coordinates.
It follows that finite $D_j^c$ distance to the sampled
flag is equivalent to agreement of $Y_j$. The fibre is
separable for this metric. On bounded coordinate sets within
the fibre the weighted distances are bounded by a constant
times the initial coordinate distance, using the same
operator estimates on the retained differences.
This gives the countable split and proves \eqref{eq:flaginfo}
by the argument for \eqref{eq:affineinfo}. No backward
splitting was used to define the observation in that formula.

\section{Correlated driving processes}\label{s:correlated}

For a hyperbolic system in Theorem~\ref{t:hypergen}, if the
law given $\Zed$ is absolutely continuous with respect to the
marginal law almost surely, the latter has the same exact
dimension. This follows by differentiation and requires
no finiteness of the mean log density. We give another
criterion that allows singular conditioning. For the affine
marginal in the finite alphabet case, see Feng
\cite[Theorem 1.2]{Fe}, who also allows singular matrices.

\begin{corollary}\label{c:correlated}
Replace the iid matrix process in Corollary~\ref{c:flags}
by a stationary ergodic one, with the same log moment.
For each top partial flag the conditional law given the
future matrices is exact dimensional, with dimension
\eqref{eq:flags} and information \eqref{eq:flaginfo}.
The analogous statement for the other flag uses the past.
For a stationary ergodic affine process with the moment of
Corollary~\ref{c:affine} and negative top exponent, the
stationary series given the future has exact dimension
$\sum_i J_i/|\lambda_i|$ with \eqref{eq:affineinfo}.
In each case the sum of the informations is
$\hf(\C)$ in the appropriate time direction.

If the single driving variable has countable range and
finite Shannon entropy, the same dimensions hold for the
marginals. In this case the ordered splitting is again
exact dimensional of dimension the sum for the two flags.
\end{corollary}

\begin{proof}
The first part is Theorem~\ref{t:main} with $\Zed=\C$
and the preceding computations. The convergence of the
affine series uses only stationarity, the moment and
the negative exponent. The opposite order of products
at negative times follows by considering the inverse
cocycle backwards.

For the marginal assertion let $W_n$ record the driving
variables at times $-n,\ldots,-1$. For the sampled word,
\begin{equation}\label{eq:past}
              \log\frac{\bP(W_n\mid\C)}{\bP(W_n)}=o(n)
                     \qquad\text{almost surely}.
\end{equation}
Indeed the two information rates coincide by the
Shannon--McMillan--Breiman theorem in reverse time and the
ergodic theorem applied to the one-symbol information given
the entire future. We apply Lemma~\ref{l:approx} with
trivial coarse data, finer data $\C$ and observation $W_n$.

For the affine series the $n$-term sum makes an exponentially
small error because the remaining term is the linear product
applied to $x_{-n}$, with $2+|x_{-n}|$ tempered as above.
For flags approximate $U_i$ by the subspace of the leading
$k_i=\dim U_i$ left singular vectors of $G_n=g_{-1}\cdots g_{-n}$
with measurable tie breaking. Indeed
\[
    \| \operatorname{proj}_{U_i^\perp}G_n\|
             \le e^{\chi_{i+1}n+o(n)},\qquad
    \sigma_{k_i}(G_n)\ge e^{\chi_i n-o(n)}.
\]
For the first estimate decompose the domain at $-n$ into
the Oseledets spaces. Their projections are tempered,
the first $i$ images are killed and the operator bound
on each other space follows from the inverse products.
For the second restrict to the top $i$ spaces at $-n$
and use the inverse norm on $U_i$. The ratio bounds the
sine of the maximal angle, giving the required exponential
approximation at every selected cut. These approximations
form a flag if one common singular basis is used.

Finally the opposite flag is measurable in $\C$. Denote
the two flags by $U,V$ and embed them separately in
Euclidean spaces. At the sampled pair the level-$j$ joint
cube has log mass
\[
        \log\bP(Q_j(U))+\log\bP(Q_j(V))+o(j).
\]
In fact the conditional cube probability for $U$ given
$\C$ has this log comparison with its marginal by
Lemma~\ref{l:approx}. The intermediate conditioning on the
cube of $V$ is squeezed between them by \eqref{eq:easy}
in both comparisons. The proof of that inequality allows
the data to vary with $j$. This proves additivity for
the pair and hence for the ordered splitting as in
Section~\ref{s:flags}.
\end{proof}

\begin{example}[A deterministic future with an irregular marginal]
The unrestricted marginal conclusion fails even for a compact
family of affine contractions on the line driven by a process
of zero metric entropy. Take the dyadic odometer
$S\theta=\theta+1$ on the $2$-adic integers with Haar measure.
Let $A\subset\N_{\ge1}$ be infinite with lower density zero and
upper density one, for instance by alternating intervals of
rapidly increasing lengths. Form $X(\theta)$ by putting the
successive independent fair bits of $\theta$ in the positions
of $A$ in a binary expansion, with zeros elsewhere.
This is a continuous injection. Its law is non-atomic and
has lower and upper local dimensions zero and one almost
everywhere, since each occupied level-$j$ interval has
mass $2^{-|A\cap[1,j]|}$.

Fix $0<r<1$ and use the map
\[
                  f_\theta(x)=rx+X(S\theta)-rX(\theta).
\]
The process is stationary ergodic with stationary solution
$X(\theta)$. The future maps determine this point. Indeed if
two parameters have identical future maps then their values
of $X$ after $k$ steps differ by $r^k$ times the initial
difference. Along $k=2^n$ both parameters return to their
starting values in the limit, so the initial difference is
zero. Measurability follows from compactness and continuity.
Thus the conditional law is a point mass, although the
marginal is not exact dimensional. The driving process is a
factor of the odometer, whose finite cyclic factors generate
and all have zero entropy.
\end{example}

\tocgroup{VI. Arbitrary observations of the Oseledets splitting}
\section{Sums of intermediate spaces}\label{s:sums}

The preceding flag applications have only negative tangent exponents. We now
give formulas that work also for a single middle subspace,
for several sums with unrelated index sets, and for arbitrary
projections between such configurations. Both signs of the
root exponents can occur.

Consider a stationary ergodic sequence $(g_j)_{j\in\Z}$ in
$\GL(d,\R)$ with the log moment of Corollary~\ref{c:flags}.
Use the splitting and notation of Section~\ref{s:flags}.
For any family $\mathcal I$ of subsets of $\{1,\ldots,N\}$
write
\[
               X_{\mathcal I}=(E_I)_{I\in\mathcal I},
                  \qquad E_I=\bigoplus_{a\in I}E_a ,
\]
as a point in the product of the corresponding Grassmannians.
Use the constant observation for the empty family.
Write $\C^+$ for the matrices from time zero onwards and
$\C^-$ for the matrices strictly before zero.

\begin{theorem}\label{t:sums}
Let $X=X_{\mathcal I}$ and $Y=X_{\mathcal J}$ for any two
families. The laws of $X$ given $(Y,\C^+)$ and $(Y,\C^-)$
are exact dimensional with constant dimensions $d^+,d^-$
given by \eqref{eq:configuration} below.
In either of the following cases, $X$ given $Y$ is itself
exact dimensional, of dimension
\begin{equation}\label{eq:twosides}
                              d^++d^- .
\end{equation}
\begin{enumerate}
\item The joint law of the two halves of the matrix process
is absolutely continuous with respect to the product of their
marginals. This includes every iid law.
\item The matrix alphabet is countable with finite single-symbol
Shannon entropy.
\end{enumerate}
In particular every such $X$ has an exact dimensional marginal
under either hypothesis.
\end{theorem}

There is no nesting requirement on the index sets. We assert
addition of two contributions \emph{within} a disintegration.
The formula does not give dimension conservation along every
chain of projections. For instance, information can be
redistributed among different gaps when an observation is
added. See also the nonconservation phenomena discussed
in \cite{LL1}. Section~\ref{s:defect} gives the precise
defect and a criterion for its vanishing.

The projections of Ledrappier and Lessa
\cite[Section 2.3]{LL2} are included. Their Theorem 2.7 treats
a single step without countability. Theorem 2.8 adds the
increments along a monotone path for countable support.
Section~\ref{s:config} gives this additivity for arbitrary
iid laws. For such a projection the given configuration
already contains the descending flag, so that $d^-=0$.
For the middle subspace, even the unconditional distribution
can require both terms of \eqref{eq:twosides}.

\subsection{Conditioning on one side}

Use $(\C^+,X,Y)$ as the present system, the point coordinate
being $(X,Y)$ in a compact product of Grassmannians with its
smooth diagonal action. Its natural extension is the two-sided
matrix process since the configurations are functions of that
process. The moment follows as in Section~\ref{s:flags}. At
each $E_I$ the tangent exponents are
\[
                       \chi_b-\chi_a,\qquad a\in I,\quad b\notin I,
\]
with the multiplicities from the Hom spaces. The same quotient
calculation as in \eqref{eq:roots} proves this, now with
both signs allowed. In particular there is no zero exponent.
Constant coordinates can be omitted, with the claims immediate
if all coordinates are constant.

The observation $\Zed=\C^+\vee Y$ is decreasing by equivariance
and generates backwards. Thus $\G$ is full,
$d^u(\G)=0$ and Theorem~\ref{t:hypergen} gives the assertion
about $d^+$, since $Y$ is fixed in this conditional law.
Reverse time, acting by $g_{-1}^{-1}$ at the first step, to
obtain the assertion about $d^-$. We compute the two answers
before joining them.

\section{Reading a configuration by gaps}\label{s:config}

For a family $\mathcal A$ put
\[
   S_{\mathcal A}(a)=
    \{b\ge a: b\in I\text{ whenever }a\in I\in\mathcal A\}.
\]
These sets contain $a$ and are transitive in the sense that
$b\in S_{\mathcal A}(a)$ implies
$S_{\mathcal A}(b)\subset S_{\mathcal A}(a)$.
Such a system of sets $S$ describes an admissible topology
of \cite{LL2}. Its opens are the unions of the $S(a)$.
Write $[S]=(E_{S(a)})_a$. The observation $[S_{\mathcal A}]$
is equivalent to $(V,X_{\mathcal A})$, where
$V=(V_a)_a$ is the descending flag. Indeed $E_{S_{\mathcal A}(a)}$
is the intersection of $V_a$ with the observed spaces whose
index sets contain $a$. Conversely, use sums to recover the
observed spaces and $V$.

Put $S=S_{\mathcal I\cup\mathcal J}$ and
$S'=S_{\mathcal J}$. Thus $S(a)\subset S'(a)$.
List the distinct positive gaps $b=\chi_a-\chi_c$ for
$c\in S'(a)\setminus S(a)$. At each such gap write
\begin{align*}
        S_{\ge b}(a)&=S(a)\cup
            \{c\in S'(a):\chi_a-\chi_c\ge b\},\\
        S_{>b}(a)&=S(a)\cup
            \{c\in S'(a):\chi_a-\chi_c>b\}.
\end{align*}
These systems are transitive. Along a pair of consecutive
inclusions either both belong to $S$, or the total gap
meets the threshold and the composition belongs to $S'$.
Thus we pass from $S$ to $S'$ by allowing more pairs,
starting with the largest gaps. The answer for the first
conditional dimension is
\begin{equation}\label{eq:configuration}
       d^+=\sum_b
              \frac{\sI\big(g_{-1};[S_{>b}]
                    \mid\C^+,[S_{\ge b}]\big)}{b}.
\end{equation}
For $d^-$ reverse the order of indices, negate the exponents
and use the reverse process with the same subspaces.
The conditioning then uses $\C^-$ and the new letter
is $g_0^{-1}$.

\subsection{Identifying a global class}

Fix a regular history and a second one with the same $\C^+,Y$.
Write primed symbols for the second splitting. They have the
same $V$. Use the first splitting as a system of coordinates.
There is a unique matrix $h$, unit lower triangular in these
blocks, sending each $E_a$ to $E_a'$. On $E_a$ use the
lift to $E_a'$ of the identity on $V_a/V_{a+1}$.
For any $I$ the second space is a graph over $E_I$ with
matrix
\[
                      B_I=h_{I^c,I}(h_{I,I})^{-1}.
\]
In particular, equality of all observations in $\mathcal A$
is equivalent to $h_{ca}=0$ whenever $c>a$ and
$c\notin S_{\mathcal A}(a)$. For any $b$, vanishing of all
entries of $B_I$ of gap $<b$ is equivalent to vanishing
of the corresponding entries of $h_{I^c,I}$. This follows
in both directions by right multiplication by a lower
triangular matrix, since such multiplication can only
increase the gap of a contribution.

After $n$ steps the $(c,a)$ entry of $B_I$ is transported
by left composition on $E_c$ and inverse right composition
on $E_a$, so a nonzero entry has size
$\exp((\chi_c-\chi_a)n+o(n))$. Every such entry decays.
As in Section~\ref{s:explicit}, comparison with Grassmannian
distance costs a tempered distortion in these moving
coordinates. Consequently for a negative tangent exponent
$-b$, the finite-distance class for its cut
\eqref{eq:cuts} is exactly agreement on $[S_{\ge b}]$.
This assertion uses $h_{ca}=0$ for $c\notin S'(a)$ from the
given $Y$. Negative tangent exponents contributing no new
pair simply repeat an observation.

These global classes are separable in the leaf metric.
Indeed in the product of graph coordinates about the
reference splitting, all differences in a class through
the reference have only entries of gap at least $b$.
On bounded sets of such coordinates, distances after
transport are bounded by $e^{-bn+o(n)}$ times the original
coordinate distance. For the finitely many initial steps
use smoothness on bounded closed sets, and for the later
steps use the graph charts and the operator estimates
above. This proves the assertion by the strict margin
in the cut.

\subsection{Comparing informations}

For every intermediate system $R$ the observation
$\F_R=\C^+\vee[R]$ satisfies
$(\F_R)_{-1}=\F_R\vee g_{-1}$.
The finest is $\U$ and the coarsest is $\Zed$. By the
global class description, the local plaque partition at
$-b$ refines $\F_{S_{\ge b}}$ by a countable split on almost
every fibre. Hence the information up to that layer is
$J(\F_{S_{\ge b}},\U)$ by Lemma~\ref{l:pieces}.
As before, compatibility follows from invertible transport,
and finiteness follows from the chain rule and
Theorem~\ref{t:main}. Subtracting successive layers gives
\eqref{eq:configuration} by \eqref{eq:layer}. All remaining
layers, including possible ones after the last change,
have zero increment.

For iid laws the numerator in \eqref{eq:configuration}
equals the fibre entropy in \cite[eq.~(2.2)]{LL2} between
the two indicated configurations. Indeed the past flag
$U$ is independent of $\C^+$, and together with $V$ it
determines the splitting. Since each configuration contains
$V$, its conditional refinement law is unchanged on
also giving $\C^+$. Conditioning further on $g_{-1}$ gives
the transport by that matrix of the refinement law one
step earlier, by the same independence at time $-1$.
The mean log density is exactly the indicated information.
Within a tied group one may allow the pairs individually
in any order. The gap of a composition of two strict pairs is
larger than either, so transitivity still holds. The chain
rule adds their informations with the same denominator.
Reversing this order gives the monotone paths of
\cite[Theorem 2.8]{LL2}.

\section{Rectangles of opposite flags}\label{s:rectangle}

Write $U,V$ for the increasing and descending flags.
The observations in Theorem~\ref{t:sums} are smooth functions
of $(U,V)$ on the open set of opposite flags. We need some
local uniformity, including when a function loses rank.

\begin{lemma}\label{l:rect}
The set of opposite flags is covered by countably many open
rectangles with compact closures inside that set. On each
rectangle use fixed local coordinates for $X,Y$. For either
observation $Z=X,Y$ the chords obtained by varying $U$
alone are in one of the cones of Lemma~\ref{l:cones}, and
those obtained by varying $V$ alone are in the other.
Moreover, uniformly on the closure,
\begin{align}
 &d(Z(u',v'),Z(u,v)) \nonumber\\
 &\quad\asymp
   \max\big\{d(Z(u',v),Z(u,v)),d(Z(u,v'),Z(u,v))\big\}.
                                  \label{eq:rect}
\end{align}
All constants may depend on the rectangle.
\end{lemma}

\begin{proof}
When $V$ is fixed, the graph coordinates at the first
splitting are strictly lower triangular as in
Section~\ref{s:config}. When $U$ is fixed they are strictly
upper triangular. At a chosen reference pair use the corresponding
two groups of blocks as fixed coordinates in the product of
Grassmannian charts. The norm on each group can be the maximum
of the block norms. For all nearby starting pairs choose local
frames continuously on each summand. The coordinate changes
from graph coordinates about the starting splitting to these
fixed coordinates have derivative close to the identity near
zero, by smoothness and a matching choice of reference frames.
Integrating on a short segment from zero gives both cone
conditions on sufficiently small closed rectangles. This
argument bounds each chord by its own length scale, even
when a large change in flags has a small image. Shrink the
rectangles for both observations and use second countability.

For two consecutive edges in different cones, the norm of
their sum is at least half the larger edge norm, by looking at
the dominant component of the larger edge. Thus either diagonal
of a rectangle of four images bounds all four edges, up
to a constant. Conversely the other diagonal is bounded
by the sum of the two edges at the initial corner. The
triangle inequality proves \eqref{eq:rect}.
\end{proof}

\subsection{Conditioning a product on a transverse observation}

The following argument applies to arbitrary input probabilities.
It also gives a bound in both directions on the conditional density.

\begin{lemma}\label{l:product}
Let $\lambda=\alpha\otimes\vartheta$ be a probability on a
compact product of metric spaces. Suppose $Y$ is continuous
into $\R^q$ and that, for a fixed $C>1$, whenever two opposite
corners of a rectangle have images in $B(y,r)$, both other
corners have images in $B(y,Cr)$. Write $\lambda_y$ for the
conditional law given $Y=y$ and $\pi_y$ for the product of
its two marginals. For $\eta=Y_*\lambda$ and almost every $y$,
\[
     K_y^{-2}\pi_y\ \le\ \lambda_y\ \le\ K_y^2\pi_y,
       \qquad K_y=\liminf_{r\downarrow0}
        \frac{\eta(B(y,Cr))}{\eta(B(y,r))}
       \le C^{\mi_\eta(y)}\le C^q .
\]
In particular the conclusion holds under \eqref{eq:rect}.
\end{lemma}

\begin{proof}
In \eqref{eq:rect} the distance between the two given images
is less than $2r$. Both edges at the first corner are therefore
bounded by a constant times $r$, giving the hypothesis.
Iterating an eventual lower bound $C^t$ on the ratio along
geometric radii gives lower local dimension at least $t$,
which proves the bound on $K_y$. The last bound uses the ambient dimension.

Let $D_r=Y^{-1}B(y,r)$, $m_r=\lambda(D_r)$ and
$\lambda^r$ be the normalized restriction to $D_r$.
On the square of the product use the involution
\[
             \tau((u,v),(u',v'))=((u,v'),(u',v)).
\]
It preserves $\lambda^{\otimes2}$ and sends $D_r^2$ into
$D_{Cr}^2$. Thus
\[
          \tau_* (\lambda^r)^{\otimes2}
          \ \le\ (m_{Cr}/m_r)^2(\lambda^{Cr})^{\otimes2}.
\]
As $r\downarrow0$, $\lambda^r$ converges weakly to
$\lambda_y$ for almost every $y$, by differentiation
applied to a countable dense set of continuous tests.
Take a sequence realizing the lower limit and pass to the
limit against nonnegative continuous functions. This gives
$\tau_*\lambda_y^{\otimes2}\le K_y^2\lambda_y^{\otimes2}$.
Apply $\tau$ again for the reverse bound. The first
marginals on the two sides are $\pi_y$ and $\lambda_y$,
as required.
\end{proof}

One can in fact make the dependence arbitrarily weak by
choosing small rectangles in Lemma~\ref{l:rect}. Use the
maximum of the two coordinate norms and take cone aperture
$a\in(0,1)$, meaning that the smaller component of an edge
is at most $a$ times the larger one. For a third image at
distance $M$ from $y$, each component of its displacement
is bounded by $r+a(M+r)$, strictly, by comparison with the
appropriate endpoint. Thus $C=(1+a)/(1-a)$ works. The smooth
frames there allow $a$ arbitrarily small. The conditional
mutual information is at most
\[
                  \frac{K_y^2-1}{K_y^2+1}\log K_y^2=O_q(a^2),
\]
by bounding $t\log t$ by its secant on $[K_y^{-2},K_y^2]$
and using mean one. When $K_y=1$ the law is a product.

There is also a bound by $\log K_y$, useful for large $K_y$.
The product of the projections of $D_r$ is open in the
product and lies between $D_r$ and $D_{Cr}$. On the same
sequence, pass to a weakly converging subsequence of the
normalized restrictions to these product sets. The limit is
a product dominating $\lambda_y$ up to the factor $K_y$.
Apply the chain rule for relative entropy to this product.
Neither estimate needs uniform doubling at all radii.

\subsection{Proof under absolute continuity of the two halves}

Cover the samples by the rectangles of Lemma~\ref{l:rect}.
Fix one with positive probability. Let $\lambda$ be the
law of $(U,V)$ under independent past and future conditioned
on that rectangle. This is a product because the two flags
are read from separate halves. Use the closure as compact
space and put $Y$ in local Euclidean coordinates. Write
$\lambda_y$ for its law of flags given $Y=y$ and
$\alpha_y,\vartheta_y$ for the two marginals of
$\lambda_y$. Let $\rho$ be the true process law restricted
to the same rectangle and normalized.

We use the following transfer throughout. Under domination
of two probability laws (absolute continuity suffices),
their conditionals given the same observation are absolutely
continuous in the same order at almost every sample of the
first law. This follows by conditioning the density and
normalizing. After any common projection the same order
holds, and at such a sample differentiation identifies both
local dimensions separately.

The restricted true law $\rho$ is absolutely continuous both
with respect to the unrestricted true law and with respect
to the independent halves restricted to the rectangle.
Thus the conditional point laws in the first assertion of
Theorem~\ref{t:sums} for either comparison law have the same
local dimensions at $\rho$-typical samples. Under the restricted
independent halves, the law of $X$ given $\C^+,Y$ is the
law given $V,Y$, since $U$ is independent of the future.
By Lemma~\ref{l:product}, conditioning $\lambda_y$ on $V=v$
gives a law of $U$ absolutely continuous with respect to
$\alpha_y$. Thus at $\rho$-almost every sample $(u,v)$,
with $y=Y(u,v)$ and $x=X(u,v)$, the two laws
\[
      X(\,\cdot\,,v)_*\alpha_y,\qquad
      X(u,\,\cdot\,)_*\vartheta_y
\]
have local dimensions $d^+$ and $d^-$ at $x$, respectively.
For the second assertion use the same argument with the
halves interchanged. Comparing only at true samples leaves
the dimension on the unused part of the reference law unrestricted.

By \eqref{eq:rect} for $X$, the mass of a ball at $x$ under
$X_*(\alpha_y\otimes\vartheta_y)$ is squeezed between products
of ball masses for these two laws, with constant changes of
radius. Its local dimension is therefore $d^++d^-$.
The true conditional flag law on the rectangle is absolutely
continuous with respect to $\lambda_y$, hence also with
respect to this product before projection. Transfer once
more and remove the rectangle restriction by differentiation.
This proves \eqref{eq:twosides} in case (i).

\section{Joining over a given configuration for a finite-entropy alphabet}\label{s:finitecase}

We finish Theorem~\ref{t:sums}. Denote by $A_k$ the word
$g_{-1},\ldots,g_{-k}$ and by $B_k$ the word $g_0,\ldots,g_{k-1}$.
Keep the order of revelation as displayed. Set
\[
        \A=Y\vee\C^+,\quad \B=Y\vee\C^-,\quad
        W=Y\vee A_k,\quad V'=B_k .
\]
The observation $Y$ need not be decreasing. We use only the
fact that a known word transports $Y$ bijectively.

\begin{lemma}
In case (ii), almost surely,
\[
    \log\frac{p(A_k\mid\A)}{p(A_k\mid Y)}=o(k),
          \qquad
    \log\frac{p(B_k\mid\B)}{p(B_k\mid Y)}=o(k).
\]
\end{lemma}

\begin{proof}
Write $h=\sH(g_{-1}\mid\C^+,Y)$. With $A_j$ already known
one has $Y_{-j}$ from $Y$ and conversely. Hence the usual
one-step expansion and the ergodic theorem give
$-\log p(A_k\mid\A)=kh+o(k)$. With $Y$ alone given, fix $m$
and for the first $m$ places use the unconditional symbol
probabilities as predictions. At step $j\ge m$ use the law of
$g_{-j-1}$ given $Y_{-j}$ and the $m$ matrices beginning at
$-j$. This is an available prediction from $Y,A_j$. Its
limiting mean log loss per symbol is
$\sH(g_{-1}\mid Y,B_m)$ by the ergodic theorem.
The likelihood test of Section~\ref{s:windows} bounds
$-k^{-1}\log p(A_k\mid Y)$ from above in the limit by
this number, which tends to $h$ as $m\to\infty$. Finite
single-symbol entropy justifies both integrability and
this last convergence. Inequality~\eqref{eq:predict} gives
the other side. Reverse time for $B_k$.
\end{proof}

For $k=\lceil Cn\rceil$ with $C$ sufficiently large,
$A_k,B_k$ give exponential approximations to $U,V$ by
the singular vector argument of Section~\ref{s:correlated}
in both directions. The estimated flags are eventually
opposite almost surely. Evaluating $X$ on them, with any
fixed fallback on failure, gives a predictor from the two
words at distance $<2^{-n}$ eventually almost surely, since
the evaluation is smooth near the sampled pair.
This implies \eqref{eq:decoded} with $W,V'$ for the level-$n$
cell of $X$. Indeed for each prediction only boundedly many
cells can be within $2^{-n}$. The probability of drawing one
of them with conditional mass below $e^{-\eps n}$ is summable.
No uniform control of the approximation on all words is needed.

Now apply the proof of Proposition~\ref{p:upper} with $Y$ in
place of $\Zed$. It requires only the inclusions
$Y\subset\A$, $Y\subset W\subset\B$ and the two estimates
\eqref{eq:windowbounds}. The latter hold by the lemma, using
also \eqref{eq:predict} to compare $p(B_k\mid W)$ with
$p(B_k\mid Y)$. The density for $W$ is the sampled word
ratio since $Y$ is already known. This gives the upper bound
$d^++d^-$. On a patch of Lemma~\ref{l:rect}, equality of
$\A$ fixes the descending flag $V$ and equality of $\B$
fixes $U$. Thus Proposition~\ref{p:lower} and
Lemma~\ref{l:cones} give the matching lower bound with
the same conditioning on $Y$. This proves case (ii) and
completes the proof of Theorem~\ref{t:sums}.

\section{When does dimension add along a projection?}\label{s:defect}

Use either hypothesis of Theorem~\ref{t:sums} in this section. Write $d(X\mid Y)$ for the exact dimension
of the conditional law of $X$ given $Y$ and $d(X)$ for the
dimension without conditioning. Use $d^+(X\mid Y),d^-(X\mid Y)$ to
denote the two separate contributions in \eqref{eq:twosides}.

\subsection{A middle space}

If parts $U',V'$ of the two flags together determine $X$, then
\[
 d^+(X\mid Y)=d(X\mid Y,V'),\qquad
 d^-(X\mid Y)=d(X\mid Y,U').
\]
Indeed giving $V'$ makes no change when the future is known,
and when the past is known it determines $X$. Interchange the
two halves for the other identity. In particular
\[
 d(E_a)=d(E_a\mid V_a)+d(E_a\mid U_a),\qquad
 d(U_a,E_a)=d(U_a)+d(E_a\mid U_a).
\]
For the second equality, the future-side contribution for the
pair is that for $U_a$ alone, since for fixed $V_a$ adjoining
the intersection $U_a\cap V_a$ is locally bi-Lipschitz onto
its image on the open set of transverse pairs. The past-side
contribution is the one for $E_a$ alone. The same holds
with $V_a$ in place of $U_a$.

For three distinct exponents, \eqref{eq:configuration} becomes
\[
        d(E_2)=
        \frac{\sI(g_{-1};E_2\mid\C^+)}{\chi_2-\chi_3}
         +\frac{\sI(g_0;E_2\mid\C^-)}{\chi_1-\chi_2}.
\]
Indeed only one pair changes on each side. Even for iid matrices
one should keep the two conditionings, or equivalently give
the corresponding opposite flags.

\subsection{A nonnegative sum over gaps}

Suppose $A$ is a subtuple of $B$, itself a subtuple of $L$.
We compute the defect
\begin{equation}\label{eq:defect}
       d(L\mid A)-d(B\mid A)-d(L\mid B).
\end{equation}
Form two sums, one for each orientation. We give the instructions
for the future side. Put
\[
       h(F\mid D)=\sI(g_{-1};F\mid\C^+,D).
\]
List all the distinct positive gaps in increasing order
$r_1<\cdots<r_m$. For a tuple $F$, let $F^{[j]}$ be the
configuration corresponding to
\[
       S_F(a)\cup\{c>a:\chi_a-\chi_c>r_j\},
                 \qquad r_0=0 .
\]
Here $S_F$ is from Section~\ref{s:config} for the family
defining $F$. In particular $F^{[0]}=V$ and $F^{[m]}$
is equivalent to $(V,F)$. For $1\le j<m$ set
\begin{align*}
       D_j&=(A,B^{[j]}),\\
       \Delta_j&=h(L^{[j]}\mid D_j)-h(L^{[j]}\mid B),\\
       \delta_j&=d^+(L^{[j]}\mid D_j)-d^+(L^{[j]}\mid B).
\end{align*}

\begin{proposition}\label{p:defect}
The defect \eqref{eq:defect} is the sum over both orientations of
\begin{equation}\label{eq:defectprice}
         \sum_{1\le j<m}
                 (r_j^{-1}-r_{j+1}^{-1})\Delta_j ,
        \qquad 0\le r_1\delta_j\le\Delta_j\le r_j\delta_j .
\end{equation}
For the second orientation reverse time and the order of the
spaces throughout, as for \eqref{eq:configuration}. In particular
dimension adds exactly if, at every interior cut on either side,
\begin{equation}\label{eq:defecttest}
          \sI\big(\Q_n(L^{[j]});B\mid\C^+,D_j\big)=o(n)
\end{equation}
in the notation of that orientation. Here $\Q_n$ is a dyadic
mesh of size $2^{-n}$ in a smooth Euclidean embedding.
\end{proposition}

\begin{proof}
The joint observation of two systems of neighbourhoods
has as neighbourhoods their pointwise intersections, by
taking intersections and sums of subspaces. Hence, for
$D$ a subtuple of $F$, adjoining $D$ to the successive
$F^{[j]}$ gives precisely the configurations for $F$ over
$D$ in \eqref{eq:configuration}, allowing repetitions.
Indeed the new neighbourhoods are $S_F(a)$ together with
those $c\in S_D(a)$ beyond the gap threshold. Thus
\[
       d^+(F\mid D)=\sum_{j=1}^m
        \frac{h(F^{[j]}\mid D)-h(F^{[j-1]}\mid D)}{r_j}.
\]
Since $B^{[j]}$ is read from $L^{[j]}$, the chain rule gives
\[
       h(L^{[j]}\mid A)-h(B^{[j]}\mid A)
                      -h(L^{[j]}\mid B)=\Delta_j ,
\]
with zero at $j=0,m$. Summation by parts proves the identity.

To see the sign, take $L^{[j]}$ alone as point and compare
the two observations $\C^+\vee D_j\subset\C^+\vee B$.
Both are available on the natural extension of the system
with this point and the future, and both generate the whole
extension backwards. The relative and folding entropies are
zero. By Theorems~\ref{t:main} and~\ref{t:hypergen},
$\Delta_j$ is the sum of the losses of the stable dimension
increments weighted by their gaps, and $\delta_j$ is the
same sum without weights. Each loss is nonnegative by
\eqref{eq:order}. Only gaps at most $r_j$ occur in these
sums with nonzero increments, by the truncation and
Section~\ref{s:config}. This proves the bounds.

Finally, the left side of \eqref{eq:defecttest} divided by
$n\log 2$ tends to $\delta_j$. Indeed the two conditional
cell informations converge after this normalization to
their respective dimensions almost surely, by
\eqref{eq:gridpoint}. For convergence in mean, note that there
are $O(2^{qn})$ cells for an embedding into $\R^q$,
and for $K>q\log 2$ the total entropy from probabilities
below $e^{-Kn}$ is $O(2^{qn}Kn e^{-Kn})$, uniformly in
the conditioning, for large $n$. Subtract the two limits
and use the strictly positive coefficients in
\eqref{eq:defectprice}.
\end{proof}

\begin{example}
Take iid pairs $(i,j)\in\{0,1\}^2$ with any joint law and use
\[
     g(i,j)=
        \begin{pmatrix}1&0&0\\ i&e^{-a}&0\\ j&0&e^{-b}\end{pmatrix},
                     \qquad \log 2<a<b .
\]
Here the exponents are $0,-a,-b$. The last two spaces
are the coordinate lines, and $U_1$ is spanned by
\[
   \left(1,\ \sum_{k\ge0}e^{-ak}i_{-1-k},\
              \sum_{k\ge0}e^{-bk}j_{-1-k}\right).
\]
Indeed this bounded frame conjugates the cocycle to the
constant diagonal one. The plane $U_2$ records just the
last series. Each series reveals its digits by separation.
With $L=(U_1,U_2)$, $B=U_2$ and $A$ empty, we get
\[
 d(L)=\frac{\sH(i)}a+\frac{\sH(j\mid i)}b,\quad
 d(B)=\frac{\sH(j)}b,\quad
 d(L\mid B)=\frac{\sH(i\mid j)}a .
\]
At each cut $a\le r_k<b$ the truncated $L$ records exactly
the first series, while the truncated $B$ is constant.
Thus $\Delta_k=\sI(i;j)$ there. All other terms vanish,
including those on the reverse side. The defect is
$\sI(i;j)(1/a-1/b)$, positive precisely for dependent
digits. The third gap $b-a$ makes no additional contribution,
even when it equals $a$.
\end{example}

\tocgroup{VII. Joinings and regularity of graphs}
\section{Local dimensions at different resolutions}\label{s:weighted}

We now leave the setting of matrices. In a joining of smooth
systems the same information can appear in two coordinates at
very different scales. We compute the mass of a box whose sides
shrink at independently specified exponential rates. In two
coordinates the result takes the particularly simple form
\eqref{eq:common} below. It gives a test for nullity of all
H\"older graphs of a given exponent.

Consider an ergodic stationary trajectory with environment $c$
as in Section~\ref{s:general} and finitely many points
$\boldsymbol{x}=(x^1,\ldots,x^d)$, each on its own compact
manifold, evolving by
\[
                     x^a_1=f^a_c(x^a).
\]
Each coordinate satisfies one of the regularity assumptions of
Section~\ref{s:local}. Assume no zero exponent in any coordinate.
The joint law is arbitrary under these conditions. All dimensions
in this part are conditional on $\C$, unless otherwise specified.
For an ordinary deterministic joining one can take the
environment trivial.

For $\boldsymbol u=(u_1,\ldots,u_d)$ with $u_a>0$ use boxes
\[
      B_{\boldsymbol u}(\boldsymbol x,\rho)
                       =\prod_a B(x^a,\rho^{u_a}).
\]
A local dimension at these resolutions is the limit of the log
mass of this box divided by $\log\rho$ as $\rho\downarrow0$.
Weighted formulae in terms of lengths of names are familiar
from the weighted Shannon--McMillan--Breiman and Brin--Katok
theorems of Feng and Huang \cite[Appendix A]{FH}. Here the
weights for the successive layers of a single point can also
differ, and the observations need not have finite entropy.

\subsection{The two lists of rates}

Make the following construction once in each time direction.
Use the forward construction for negative exponents and the
backward construction for positive exponents.
In the chosen direction list the absolute values for coordinate $a$
without repetitions in increasing order
\[
                    0<r_{a1}<\cdots<r_{a m_a}.
\]
Choose an adapted finite-entropy partition for each coordinate
as in Section~\ref{s:back}, on its own system with the environment.
Write $\D^a$ for its record, including time zero, towards the
chosen direction. Use the observations
\[
 \Pp^a_0\subset\cdots\subset\Pp^a_{m_a}.
\]
In the forward construction these are $\Et_s,\ldots,\Et_0$
of Section~\ref{s:record} for that coordinate with $\Zed=\C$,
in the displayed order. In the backward construction these are
the observations of Section~\ref{s:back}, starting with the
full environment and past record and ending with the
additional observation of the point. In particular
\[
  \Pp^a_0=
       \begin{cases}
         \C\vee\D^a&\text{forwards},\\
         \G(\C)\vee\D^a&\text{backwards},
       \end{cases}
       \qquad
  \Pp^a_{m_a}=\Pp^a_0\vee x^a .
\]
The last observation in the backward construction gives the whole
coordinate history, including with folding. If the list is empty,
the initial observation already fixes the point.

For $0\le k_a\le m_a$ set
\[
    R_{\boldsymbol k}=\bigvee_a\Pp^a_{k_a},\qquad
    H(\boldsymbol k)=J(R_{\boldsymbol k},R_{\boldsymbol m}).
\]
Use $T^{-1}$ in $J$ in the backward construction.
A path increases one entry at a time from $\boldsymbol0$
to $\boldsymbol m$. Give the step from $\boldsymbol k$
to $\boldsymbol k+\mathbf e_a$, with $i=k_a+1$, the weight
$w_{ai}=u_a/r_{ai}$. Its contribution is
\begin{equation}\label{eq:contribution}
       w_{ai}\, b_{ai}(\boldsymbol k),\qquad
       b_{ai}(\boldsymbol k)=H(\boldsymbol k)
                                    -H(\boldsymbol k+\mathbf e_a).
\end{equation}

\begin{theorem}\label{t:weighted}
All $H$ are finite and independent of the choices in the
construction. The decreases $b_{ai}(\boldsymbol k)$ are
nonnegative and nonincreasing as any other entry of
$\boldsymbol k$ increases. On almost every trajectory,
simultaneously for all $\boldsymbol u>0$, the conditional
point law given $\C$ has local dimension $D(\boldsymbol u)$
at resolutions $\boldsymbol u$, given as follows.
In each direction take the steps in order of nonincreasing
weight and sum \eqref{eq:contribution}. Add the two results.
Each directional sum is the maximum over all paths in that
direction. Thus $D$ is homogeneous, convex and piecewise linear.
It extends continuously to weights $u_a\ge0$, with zero meaning
that the coordinate is omitted.
\end{theorem}

If the joint present is independent of the forward environment,
this is a statement about the marginal law. For instance the
coordinates can have a common iid driver. The theorem also
applies to several observations of a matrix product given
the future, without this independence.

\section{Proof of the formula for boxes}\label{s:boxproof}

\subsection{Grids and records}

For fixed positive $\boldsymbol u$ take products of the cells
of Section~\ref{s:neighbour} at levels $\lceil u_a n\rceil$
in the respective coordinates. These are nested grids. The
neighbour estimate \eqref{eq:gridpoint} works unchanged, with
$n$ as index, since enlarging by any fixed number of neighbour
cells in each coordinate has bounded multiplicity. Thus lower
and upper dimensions using boxes agree with those using these
cells with divisor $n\log2$. They can only decrease when
conditioning on more information. They are preserved at
typical points of a positive restriction, by martingale
convergence of the ratios on cells. Multiplying the side lengths
by fixed positive constants does not affect either limit.

All $R_{\boldsymbol k}$ generate backwards for the direction
being used, since each of their coordinate fields does so
for its own system. They are decreasing, and any two ordered
ones satisfy \eqref{eq:compatible}, by the coordinate identities
\eqref{eq:stepE} and their backward versions. In particular all
the single-step comparisons are eligible for
Lemma~\ref{l:chain}. For each such field, both lower and upper
dimensions of the box masses of $\boldsymbol x$ given the
field are almost surely constant. Indeed the argument of
Lemma~\ref{l:fixed} and Section~\ref{s:back} works with the
product grids. On each of countably many patches the one-step
transport at the sampled point distorts each coordinate distance
by a bounded factor in both directions. In reverse time use
the common branch in the charts. Restricting to such patches
preserves both limits. Compare the transported law to the
less conditioned law at the new time by \eqref{eq:easy} and
use stationarity and ergodicity. The same holds for a single
coordinate of the point.

One may add to all the fields the whole record of any common
finite-entropy partition in the chosen direction. This preserves
all the $J$'s by \eqref{eq:nochange}. It also preserves both
local dimensions just discussed. Indeed the point diameters
after conditioning on the field $n$ steps earlier are
exponentially small in each coordinate, by \eqref{eq:pastdiam}
and its backward analogue. Apply Lemma~\ref{l:transfer} by
taking in its proof the approximation at time $Kn$ for
$K$ large enough to beat the finest of the prescribed meshes.
This also proves independence of the $J$'s and dimensions
from the initial adapted records, by a common refinement.
The fields after refinement really are obtained by adjoining
the new records, since within the initial record the
equivalence relations are the rates of approach in the chosen
time direction. For different choices of cuts, use an accuracy
valid for both. In particular we may use arbitrarily accurate
charts and the extra return indicators of
Section~\ref{s:return} simultaneously in all coordinates.
If a coordinate history with its environment has a finite orbit
of full measure, its initial field already gives that whole orbit.
Indeed the field is decreasing and generates backwards on a
finite cycle. Its steps have zero contribution and may be omitted
in the estimates below.

\subsection{One coordinate at a time}

Write $R=R_{\boldsymbol k}$, $R'=R_{\boldsymbol k+\mathbf e_a}$,
$i=k_a+1$, $r=r_{ai}$. Put $J_a=J(R,R')$. We detail why
adjoining the other coordinate fields does not require
transverse maps between different coordinates.
For any sufficiently small $\eps>0$ take the refined records
just described and denote the resulting fields by
$\wh R,\wh R'$. For coordinate $a$ use the transverse
variable $Y$ of Section~\ref{s:return} or its reverse-time
version. Then
\begin{equation}\label{eq:oneaxis}
   \wh R\vee Y=\wh R',\qquad
   J_a\le (r+4\eps)
       \mi_{Y_*\bP_z^{\wh R}}(Y(z))\qquad\text{a.s.}
\end{equation}
Indeed the variable for the single coordinate distinguishes
its next pieces. The remaining observations are common to the
two fields. On each $\wh R$-atom it is a Lipschitz function
of $x^a$ alone. The pullback bound \eqref{eq:pull} and its
cost hold on the refined atoms since the geometric comparison
was for all regular pairs in the given pieces, and the same
return times and reference charts can be used. Now apply
Proposition~\ref{p:ball}. In particular $J_a$ is finite.
So all $H$ are finite and $J_a=b_{ai}(\boldsymbol k)$ by
the chain rule.

Let $d_a(R)$ denote the dimension of $x^a$ given $R$.
It exists and
\begin{equation}\label{eq:coordinateprice}
             J_a=r\big(d_a(R)-d_a(R')\big).
\end{equation}
In fact keep all other entries fixed and argue from the end of
this coordinate's list, where $x^a$ is known. Apply
Proposition~\ref{p:bounds} with $x^a$ as point, using
\eqref{eq:oneaxis} and the diameter bound with exponent
$r-2\eps$. The two bounds close as $\eps\downarrow0$, as
in \eqref{eq:trap}. If other entries are increased, use the
same transverse coordinate in \eqref{eq:oneaxis}. Its lower
dimension can only decrease. For the original entries any
almost sure lower bound on that transverse dimension is at most
$d_a(R)-d_a(R')$, by the restriction argument of
Proposition~\ref{p:bounds}(i). This proves the asserted
monotonicity after letting $\eps$ tend to zero.

\subsection{Following the order of the weights}

At $R_{\boldsymbol m}$ all points are known. Proceed from
the end of a path ordered as in the theorem. Suppose the
box dimension given $R'$ exists and equals $D'$. We claim that
the one given $R$ equals $D'+u_a J_a/r$.

For the lower bound use \eqref{eq:oneaxis}. The proof of
Proposition~\ref{p:bounds}(i) now gives
\[
       \mi_{\boldsymbol u}(R)
                       \ge D'+u_a J_a/(r+4\eps).
\]
Indeed after adding the records, project a box of parameter
$\rho$ to the transverse coordinate. Its image is contained
in a ball of radius $O(\rho^{u_a})$ on the given atom. For a
contributing fibre use a box with doubled side lengths around
a point of its restriction. The two mass estimates multiply
as in that proposition. To pass from a restriction to the
original law one can estimate the mass of the cell containing
the centre by this box estimate with a fixed enlargement,
then use the grid argument above.

For the upper bound let
\[
        c_\eps=
        \min_{b:\,k_b<m_b}
                  \frac{r_{b,k_b+1}-2\eps}{u_b}.
\]
In the observation $\wh R$ taken $n$ steps earlier, the point
diameters now are bounded by $O(e^{-n u_b c_\eps})$ in every
coordinate, zero in finished coordinates. Thus
\[
                 \ma_{\boldsymbol u}(R)\le D'+J_a/c_\eps .
\]
Here is a cell proof of this version of
Proposition~\ref{p:bounds}(ii). Use the cells above at index
$\lfloor nc_\eps/\log 2\rfloor$. Retain the good sets
$\Gamma_N$ in that proof for the refined pair, bounding the
density by $\exp(n(J_a+\delta))$, with the indicated diameter
control. Within the fine conditional the fraction of the sampled
cell retained for some $N$ is eventually at least $1/2$, by
martingale convergence. The relevant earlier atoms put all
their mass in a fixed enlargement of that cell by neighbours.
Comparison by the density and \eqref{eq:gridpoint} bounds the
fine cell mass by $\exp(n(J_a+\delta)+o(n))$ times the coarse
cell mass. Let $\delta\downarrow0$. The sampled index sequence
has bounded gaps, so this proves the upper bound.

Since the weight of the current step is largest among all
remaining ones, $c_\eps\to r/u_a$. This proves the claim.
It gives the directional dimension for $R_{\boldsymbol0}$.

For adjacent steps in different coordinates, taking the step
of larger weight first increases the sum by the difference of
weights times the decrease of its $b$ caused by the other step.
This follows by telescoping $H$ around the square. Sorting by
such switches proves the maximum formula, including ties.

\subsection{Combining the directions}

For each coordinate use a common adapted partition in both
time directions, refining if necessary. Take the joint countable
partition of these coordinate labels. Its entropy is finite by
subadditivity.
The fields $R_{\boldsymbol0}$ in the two directions are exactly
the two observations of \eqref{eq:WV} with $\Zed=\C$.
Use the product cells in Propositions~\ref{p:upper}
and~\ref{p:lower}. The finite windows determine the cell up
to bounded ambiguity by Section~\ref{s:joinproof} in each
coordinate, taking the window long enough for every $u_a$.
For multiplicity take a common countable refinement of the
patches there. For a fixed pair of records the number of
possible cells in each coordinate is bounded by applying
Lemma~\ref{l:cones} at that coordinate's own mesh. Multiply
the bounds. This proves the sum of the two formulae.
Take a common set for rational positive vectors, then use
monotonicity of boxes and continuity of the finite maximum.

Finally one may move coordinates of weight zero to the end.
On the other steps their initial observations add only
finite-entropy records to the corresponding fields of the
subsystem. The smaller and larger fields of that step both
generate the whole subsystem backwards, even when viewed in
the larger space. Thus \eqref{eq:nochange} preserves $J$. The remaining terms have zero weight. This proves
the omission rule and finishes Theorem~\ref{t:weighted}.

\section{How much information do two points share?}\label{s:pair}

Write $x,y$ for two coordinates. Use $d_x,d_y$ for their
dimensions given $\C$ and $d_{x|y},d_{y|x}$ for those given
also the other point. In each time direction let the two lists
of absolute rates be $r_i,t_j$ of lengths $m,l$. Put
\begin{align*}
   c_{ij}&=H(i-1,j-1)-H(i,j-1)-H(i-1,j)+H(i,j),\\
   p_i&=H(i-1,l)-H(i,l),\qquad q_j=H(m,j-1)-H(m,j).
\end{align*}
All these quantities are nonnegative. We use $\sum_{\rm dir}$
to sum over the two constructions, with their own rates and
coefficients. For instance,
\[
 d_{x|y}=\sum_{\rm dir}\sum_i p_i/r_i,\qquad
 d_x=\sum_{\rm dir}\sum_i\bigg(p_i+\sum_j c_{ij}\bigg)/r_i.
\]
The second equality follows from the omission rule by
telescoping. For the first, use $y$ in the forward environment.
The initial fields for $x$ then agree with $R_{0,l}$ up to
the extra record for $y$. Indeed in reverse time the whole
$y$ history is given, which is also what $\Pp^y_l$ provides.
In forward time the extra record has no effect by
\eqref{eq:nochange} or Lemma~\ref{l:transfer}. Thus these
are exactly the conditional dimensions of the point, including
when either map has folds. Exchange $x,y$ for the other two
formulae.

\begin{corollary}\label{c:table}
The dimension at resolutions $(u,v)$ is
\begin{equation}\label{eq:common}
     D(u,v)=u d_{x|y}+v d_{y|x}
       +\sum_{\rm dir}\sum_{i,j}c_{ij}
                      \max\{u/r_i,v/t_j\}.
\end{equation}
In particular
\begin{align}
     D(1,1)-d_y-d_{x|y}
       &=\sum_{\rm dir}\sum_{i,j} c_{ij}(1/r_i-1/t_j)_+ ,
                                  \label{eq:jointdefect}\\
     u d_x+v d_y-D(u,v)
       &=\sum_{\rm dir}\sum_{i,j}c_{ij}\min\{u/r_i,v/t_j\}.
                                  \label{eq:shared}
\end{align}
The last sum is the limit of the mutual information between
the two cells at levels $\lceil un\rceil,\lceil vn\rceil$
given $\C$, divided by $n\log 2$.
\end{corollary}

\begin{proof}
At an $x$ step $i$ the decrease is $p_i$ plus the sum of
$c_{ij}$ over all $y$ steps still to come. The analogous
rule holds at $y$ steps. Thus each $c_{ij}$ is taken once,
at the larger weight. This proves \eqref{eq:common} and the
two identities follow by subtraction. For mutual information
use the three cell entropies. Convergence in mean follows
from the exponential bound on cell counts, as in the proof of
Proposition~\ref{p:defect}.
\end{proof}

In particular the dimensions of the two points add to the
dimension of the pair precisely when both tables $c$ vanish.
In the deterministic case the sum of the entries in \emph{each}
table for diffeomorphisms equals
$h_x+h_y-h_{x,y}$, with the three ordinary metric entropies.
Indeed the directional totals are these entropies by
Theorems~\ref{t:main} and~\ref{t:hypergen}, and the mixed
differences telescope. Even when there is shared information,
\eqref{eq:jointdefect} can be zero for one projection and
strictly positive for the other.

\subsection{Prediction and graphs}

Fix $\alpha>0$. Given the environment and the level-$n$ cell
of $x$, consider predicting the level-$\lceil\alpha n\rceil$
cell of $y$. Define
\begin{equation}\label{eq:list}
   L(\alpha)=D(1,\alpha)-d_x
       =\alpha d_{y|x}+
           \sum_{\rm dir}\sum_{i,j}c_{ij}(\alpha/t_j-1/r_i)_+ .
\end{equation}
Thus the profile $L$ itself determines precisely the ratios
$t_j/r_i$ carrying shared mass. At $s>0$ the jump in its
derivative is
\[
                \sum_{\rm dir}\sum_{t_j/r_i=s} c_{ij}/t_j .
\]
In particular distinct ratios separate the entries, even
when the ordinary dimensions fail to do so.

For any $\eps>0$, any sequence of measurable lists of at most
$2^{n(L(\alpha)-\eps)}$ predictions from these data succeeds
only finitely often almost surely. Lists of size at most
$2^{n(L(\alpha)+\eps)}$ can succeed eventually almost surely.
Indeed the negative log of the sampled conditional probability
of the second cell given those data, divided by $n\log 2$,
tends almost surely to $L(\alpha)$ by the joint and marginal
formulae. For the first assertion the chance of hitting a
listed cell of conditional mass below
$2^{-n(L(\alpha)-\eps/2)}$ is summable. For the second list
all cells of conditional mass at least $2^{-n(L(\alpha)+\eps)}$.

\begin{corollary}\label{c:graph}
Suppose that on a set of trajectories of positive measure
one has for all pairs with the same present environment
\[
                 d(y,y')\le K d(x,x')^\alpha .
\]
Then $d_{y|x}=0$, and in each time direction
\begin{equation}\label{eq:support}
               c_{ij}>0\quad\Longrightarrow\quad
                                      t_j\ge\alpha r_i .
\end{equation}
In particular $d_x-d_{x|y}\ge\alpha d_y$, with equality
precisely when all positive entries satisfy $t_j=\alpha r_i$.
\end{corollary}

\begin{proof}
On the set, at a fixed environment, each given $x$ cell permits
only boundedly many $y$ cells at the indicated resolutions.
Take the measurable list of cells of positive conditional
mass on the set, using the conditional law restricted to it.
It succeeds there at all levels, up to a null set. Thus
$L(\alpha)=0$, which gives both conditions by
\eqref{eq:list}. The last claim follows by subtraction.
\end{proof}

\begin{corollary}\label{c:rigid}
Suppose there is also a bound with $x,y$ interchanged,
of exponent $\tau>0$, possibly on a different set of
positive measure. Every positive entry satisfies
$\alpha\le t_j/r_i\le1/\tau$. In particular, if
$\alpha\tau=1$, the two marginal distributions of
information over rates in each direction agree after
rescaling the first list of rates by $\alpha$, in the sense that
\[
  \sum_i \big(H(i-1,0)-H(i,0)\big)\delta_{\alpha r_i}
    =\sum_j \big(H(0,j-1)-H(0,j)\big)\delta_{t_j}.
\]
This includes Lipschitz bounds in both directions on positive
pieces of a measurable isomorphism. If $\alpha\tau>1$,
both marginal dimensions are zero.
\end{corollary}
\begin{proof}
Apply Corollary~\ref{c:graph} twice. All $p_i,q_j$ vanish
by nonnegativity, so the displayed measures are the two
marginals of the table after the indicated rescaling. At
$\alpha\tau=1$ it is supported on the diagonal, and above
this threshold it is empty.
\end{proof}

If only the row sums $a_i$ and column sums $b_j$ of $c$ are
known, the condition for a nonnegative table with those sums
and support \eqref{eq:support} is equality of the totals and
\begin{equation}\label{eq:tails}
              \sum_{r_i\ge r}a_i\le\sum_{t_j\ge\alpha r} b_j
                          \qquad(r>0).
\end{equation}
Necessity is immediate. For sufficiency allocate the rows in
order of decreasing rate, using any remaining eligible column
mass. At each step all earlier allocations are within the
current eligible columns, so \eqref{eq:tails} suffices.
The actual table can give a strictly stronger test, as will
be seen next.

\section{Realizing the tables}\label{s:realize}

The restrictions on one table are sharp even within contracting
examples. Allow the manifold dimensions to vary.

\begin{proposition}\label{p:realize}
Prescribe two finite nonempty increasing lists of positive
rates $r_i,t_j$, a nonnegative real matrix $c$ and
nonnegative real vectors $p,q$ of the indicated sizes.
These are realized in the forward construction by a common
finite iid driver and smooth projective actions on products
of projective spaces, with all point exponents negative.
If $q=0$ and \eqref{eq:support} holds, the entire support
of the joint law lies on an $\alpha$-H\"older graph over $x$.
\end{proposition}

\begin{proof}
Split each entry of $c,p,q$ into finitely many numbers in
$[0,\log 2]$. At each time take independent binary digits of
these entropies, independently across times. Each part of
$c_{ij}$ has one digit read by both systems at rates $r_i,t_j$,
respectively. Digits for $p_i$ and $q_j$ are read only by
the indicated system at its indicated rate. Include constant
digits if necessary to have every rate present.

Here is how to read a digit $\xi$ at any of these rates $b$.
Choose $h$ so large that $e^{-hb}<1/2$ for all the rates, and
use the affine map in $\R^h$
\[
                  z\longmapsto e^{-b} Pz+\xi e_1,
\]
where $P$ cyclically permutes the coordinate vectors.
Use its projective extension and the stationary series in
the affine chart. It stays in a fixed compact set there
and all tangent exponents of the block are $-b$. Two series
whose first different digits have index $k$, starting at
zero with the most recent digit, are at distance comparable
to $e^{-bk}$. For the lower bound examine the coordinate
of $P^k e_1$, where subsequent contributions are bounded by
$e^{-bk}e^{-hb}/(1-e^{-hb})$. In particular the series reads
the entire digit history. The graph assertion follows block
by block from \eqref{eq:support}.

We verify the individual entries even if several pairs
of rates have the same ratio. At $(i,j)$ give the future
and the histories of all digits read in rows through $i$
or columns through $j$. This observation is equivalent to
giving the future and the points in the indicated slow
blocks. It is decreasing, and its comparison with the
future and all the points satisfies \eqref{eq:compatible}.
The comparison $J$ is just the entropy of the most recent
undisclosed digits, since revealing the previous observation
adjoins the preceding letter. Thus it is
\[
            \sum_{k>i}p_k+\sum_{s>j}q_s+
                      \sum_{k>i,\,s>j}c_{ks}.
\]
It equals $H(i,j)$. Indeed before adding the auxiliary records,
the fixed plaques of Section~\ref{s:plaques} refine the indicated
observation by a countable split, as in the proof of
\eqref{eq:affineinfo}. Finite weighted distance amounts to
agreement of the slow blocks, and each resulting fibre is
separable in this distance. Apply Lemma~\ref{l:pieces} and
then \eqref{eq:nochange}. All comparisons are finite, also
directly by Theorem~\ref{t:main} with the relevant point
labels as observation. Taking the differences gives the
prescribed entries.
\end{proof}

For example, take the same two rates $1,2$ in both coordinates,
equal positive entries off the diagonal, zero diagonal and
$p=q=0$. Both projections determine the whole pair. The
marginal tests \eqref{eq:tails} allow a Lipschitz graph in
either direction, but the table excludes every exponent
greater than $1/2$ even on a set of positive mass. The
realization attains $1/2$ in both directions.

\section{Sublinear losses on an invertible graph}\label{s:lag}

Zero in \eqref{eq:list} does not suffice for a H\"older
restriction, even for an isomorphism of a smooth hyperbolic
system with itself. We quantify the failure using words on
a fixed horseshoe.

\begin{proposition}\label{p:delay}
There is a smooth diffeomorphism of a compact surface with
a hyperbolic Bernoulli measure of positive dimension having
the following property. For each $0<\beta<1$ it admits a
measure-preserving involution commuting with the dynamics,
defined almost everywhere, with graph joining $(x,y)$ such
that $L(\alpha)=0$ for $0<\alpha\le1$. Yet for each fixed
$0<\alpha<1$, given the centred word of radius $n$ of $x$,
the word of radius $\lfloor\alpha n\rfloor$ of $y$ is
eventually almost surely uniform on
$2^{\Theta(n^\beta)}$ possibilities. The conclusion is
symmetric. There is no H\"older restriction of positive
measure of any positive exponent.
\end{proposition}

\begin{proof}
Use the full two-sided shift on eight symbols coded by three
fair independent bits $(m_i,p_i,q_i)$ at every site $i\in\Z$.
Take an integer $B>18$ and eight digits $d=1,3,\ldots,15$.
On a neighbourhood of each strip
$[d/B,(d+1)/B]\times[0,1]$ use the map
\[
               (s,t)\longmapsto(Bs-d,(t+d)/B).
\]
The strips and their horizontal images are each pairwise
disjoint within their respective families. These prescriptions
extend to a smooth compactly supported diffeomorphism of the
plane and hence to the sphere. For detail, slightly enlarge
the rectangles keeping both separations. First contract
them about their centres by a common small factor, then
translate the small rectangles to the target centres and
expand along the axes to the specified images. One can move
the finitely many centres along collision-free smooth paths,
using distinct temporary positions if necessary. Choose the
small factor after choosing the paths. Each stage is realized
by a smooth time-dependent vector field equal to the prescribed
affine velocity on the moving rectangles and cut off in disjoint
neighbourhoods. The composite has the indicated positive
diagonal linear part and sends each centre to its target.

The future digits starting at zero code $s$, the past digits
in reverse order code $t$, by base-$B$ series. Thus agreement
on $[-n,n]$ gives distance at most $C B^{-n}$, and disagreement
anywhere on that interval gives distance at least $c B^{-n}$.
Each direction has a single rate $\log B$. The Bernoulli
measure is hyperbolic of dimension $2\log 8/\log B$.

Set $\theta=1-\beta$. Let $\ell_i$ be the number of
consecutive ones in the $m$ track starting at $i$ before
the first zero. Put
\[
               N_i=\lceil 2^{\ell_i/\theta}\rceil,\qquad
               q_i'=q_i+p_{i+N_i}\pmod 2.
\]
Keep $m,p$ unchanged. The rule commutes with the shift and
is an involution. Given $m,p$ it preserves the product law
of $q$. Hence the graph joining is ergodic with the same
two marginals. Both conditional dimensions are zero because
the other point is determined. Equality of all rates in
each direction gives $L(\alpha)=0$ for $\alpha\le1$.

Write $k=\lfloor\alpha n\rfloor$. Almost surely, eventually
every run starting at $|i|\le k$ is resolved in the given
word, by a union bound with exponentially small error. On
such a word the conditional law in question is exactly
uniform on $2^{M_n}$ words, where
\[
             M_n=\#\{i+N_i: |i|\le k,\ i+N_i>n\}.
\]
Indeed these distinct unread $p$ bits are independent fair
bits and each affects at least one different output site.

For the upper bound count positions where $\ell_i$ is at
least $\lfloor\theta\log_2((1-\alpha)n-1)\rfloor$. For the
lower bound count positions with $\ell_i$ equal to the
smallest integer $b$ with $2^{b/\theta}>3n$. They all have
the same delay and give distinct unread sites. In either
count the event has probability comparable to $n^{-\theta}$
and is decided by a word of length $h=O(\log n)$. Split the
sites into residue classes modulo $h$. Within each class
the trials are independent with expected count comparable
to $n^\beta/h$. The binomial tail bound and a union bound
give failure probability $O(h\exp(-c n^\beta/h))$ for
comparability in every class. This is summable, proving
$M_n\asymp n^\beta$ almost surely.

An exponent $\gamma>0$ on a positive restriction would
allow only boundedly many output words there at any fixed
$0<\alpha<\min(1,\gamma)$ per input word, by the distance
bounds. Their conditional mass tends to zero almost surely,
a contradiction by bounded convergence. Symmetry follows
from the measure-preserving involution.
\end{proof}

\subsection{There is no universal sublinear bound}

For a prescribed nonnegative $a_n=o(n)$ the same construction
can even make $M_n/(1+a_n)\to\infty$ almost surely for
each fixed $0<\alpha<1$, while still $M_n=o(n)$. Choose
increasing integers $n_b\ge4^b$ such that
$1+a_n\le 4^{-b}n$ for $n\ge n_b$, for $b\ge1$. Use delay
$4n_{b+1}$ for a run of length $b$, and delay one for
length zero. For $n_b\le n<n_{b+1}$, runs of length exactly
$b$ give at least $c_\alpha n2^{-b}$ distinct unread bits
eventually almost surely, by the same residue-class bound
with $b+1$ classes and $n2^{-b}\ge\sqrt n$. The upper
bound $o(n)$ follows by applying the ergodic theorem to runs
longer than $b_0$. Only those runs can contribute eventually
for each fixed $b_0$. Then send $b_0$ to infinity.

One can at the same time rule out a prescribed modulus of
continuity $\omega(t)\to0$ on every positive restriction,
even allowing a constant multiple. Choose $n_b$ still larger
so that $4^b\le n_b/2$ and
$\sup_{0<t\le CB^{-n_b}}\omega(t)\le B^{-2\cdot4^b}$, with $C$ the input
diameter constant. Among the sites $|i|\le4^b$, runs of
length exactly $b$ give at least $c2^b$ distinct unread
bits at depth $n_b$ eventually, again by the summable
binomial bound. The runs there are all resolved almost
surely for large $b$. But a restriction with that modulus
would permit at most one word of radius $4^b$ for each
input word of radius $n_b$ there, for large $b$.
The modulus is prescribed before choosing the involution.

\medskip
\par\medskip
\noindent\textbf{Formal verification.}
The Lean files verify parts of the likelihood estimates, conditional
counting, transverse comparisons and information calculations. The
stationary and conditional dimension formulas, their application to
matrix products and the multiscale formula are proved in the text.
\par\medskip
\par\noindent{\small\href{https://github.com/AxelHu/lean-formalizations/tree/31222ab6c3c13ea4542ad1acd637ce486f484194/moving-observations}{Lean proofs and reproduction guide}\quad\textperiodcentered\quad\href{https://github.com/AxelHu/lean-formalizations/blob/31222ab6c3c13ea4542ad1acd637ce486f484194/moving-observations/Routes.lean}{Formal statements}}\par\medskip
\phantomsection\end{document}